\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}

\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode, colorlinks, linktocpage=true]{hyperref}
\hypersetup{
	linkcolor = blue,
	citecolor = Red,
	urlcolor = PineGreen,
	bookmarksnumbered = true
}
\usepackage{enumitem}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\TT}{\mathbb T}

\newcommand{\cO}{\mathscr O}
\newcommand{\cU}{\mathscr U}
\newcommand{\cA}{\mathcal A}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\Char}{\operatorname{char}}
\newcommand{\aug}{\operatorname{aug}}
\newcommand{\cor}{\operatorname{cor}}

\newcommand{\Fr}{\operatorname{Fr}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\RHom}{\mathbf R\operatorname{Hom}}
\newcommand{\RG}{\mathbf R\Gamma}
\newcommand{\Iw}{\mathrm{Iw}}
\newcommand{\bid}[2]{\bigcap_{#1}^{#2}}
\newcommand{\Lten}{\otimes^{\mathbf L}}

\newcommand{\barQQ}{\overline{\mathbf{Q}}}
\newcommand{\QQ}{\mathbf{Q}}
\newcommand{\ZZ}{\mathbf{Z}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\Sel}{\mathrm{Sel}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\barV}{\overline{V}}
\newcommand{\chari}{\mathrm{char}}
\newcommand{\ordi}{\mathrm{ord}}

\title[Higher-rank Euler system arguments without big-image hypotheses]{Higher-rank Euler system arguments without big-image hypotheses}
\usepackage{orcidlink}
\author{Ruichen Xu \,\orcidlink{0009-0003-4555-2116}}
\address[Ruichen Xu]{Faculty of Mathematics, University of Vienna. Oskar-Morgenstern-Platz 1, 1090 Vienna, Austria.}
\email{ruichen.xu@univie.ac.at}
\date{\today}
\begin{document}
\begin{abstract}
Let $p$ be an odd prime number. Let $T$ be a finite free $\calO$-module with a continuous action of $\Gal(\barQQ/\QQ)$ with $\calO$ a $p$-adic integer ring. Assume that $\overline{T}$ is residually absolutely irreducible. In Iwasawa theory, people study the upper bound on the size of the associated Selmer group to $T$ by constructing its Euler system, and this machinery is valid under the additional assumption that the residual image of the Galois representation is \emph{big}. For example, when $T$ is a  two-dimensional Galois representation, then it requires the residual image to contain a conjugate of $\mathrm{SL}_2(\mathbf{F}_p)$. In this article, based on OpenAI's release in October 2026 \cite{OAI} and Fan--Wan's recent work \cite{FW} on the $p$-adic Birch and Swinnerton-Dyer formula for $p$-ordinary elliptic curves $E/\QQ$ with irreducible $E[p]$, we remove such big image hypothesis in the Euler system argument, for $p$-adic Galois representations and higher-rank Euler systems attached to them. As a special case, this gives an improvement on the main result in \cite{Xu} on the cyclotomic Iwasawa main conjecture for $p$-ordinary modular forms with cohomological weights.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}

\subsection{The Euler system argument}
As introduced in the abstract, in this article, we give an Euler system argument without big-image hypotheses for $p$-adic integral Galois representation of arbitrary rank, for higher-rank Euler systems.

\subsubsection{Notations and conventions}
Throughout, $p$ is an odd prime, $L/\Q_p$ is finite, $\OO$ is its ring of integers, $\varpi$ is a uniformizer, and $\F=\OO/\varpi\OO$ is its residue field. Write $e=v_\varpi(p)$, with $v_\varpi(\varpi)=1$. 

We write $G_{\Q}=\Gal(\overline{\Q}/\Q)$, and and write $G_{\Q,S}$ for the Galois group of the maximal extension unramified outside $S$. We fix an embedding $\overline{\Q} \hookrightarrow \mathbf{C}_p$ throughout. 

Let $T$ be a nonzero finite free $\OO$-module of rank $d$ with a continuous $G_{\Q}$-action unramified outside a finite set $S$ of rational places containing $p$ and $\infty$. Let $V=T\otimes_\OO L$, $\overline T=T/\varpi T$, and $T^\dagger=\Hom_\OO(T,\OO)(1)$. Fix a complex conjugation $c$ and set
\[
 r=\dim_L V^{c=-1}.
\]
Since $2\in\OO^\times$, the idempotents $(1\pm c)/2$ give integral direct summands of $T$, and the dimension of the negative eigenspace is unchanged by reduction modulo $\varpi$.

Let $\Q_\infty/\Q$ be the cyclotomic $\Z_p$-extension, let $\Q_j$ be its subfield of degree $p^j$, and write $\Gamma=\Gal(\Q_\infty/\Q)$, $\Lambda=\OO[[\Gamma]]$. Fix a topological generator $\gamma$ and put $t=\gamma-1$. The map $\Psi:G_{\Q,S}\to\Gamma\subset\Lambda^\times$ is the tautological character, with the convention that arithmetic Frobenius at $\ell\ne p$ maps to $[\ell]$, the pro-$p$ component of $\ell\in\Z_p^\times$. We put
\[
 D=\Lambda_{(\varpi)},\qquad k=D/\varpi D=\F((t)),\qquad K=\Frac(D)=\Frac(\Lambda).
\]
Indeed, $\Lambda\simeq\OO[[t]]$ is a regular local domain and $(\varpi)$ has height one, so $D$ is a discrete valuation ring (DVR). Reducing this localization inverts every nonzero element of $\F[[t]]$, giving the displayed residue field. We write $v_\varpi$ for the valuation on $K$ normalized by $v_\varpi(\varpi)=1$. The $t$-adic topology on $k$ used for cochains is its Laurent-series topology. Algebraic base change from $D$ to $k$ always means reduction modulo $\varpi$. All localizations of cohomology in this paper are performed \emph{after} forming the cohomology complexes over compact coefficient rings.

For $F/\Q$ finite abelian and disjoint from $\Q_\infty$, and for a set $S'$ containing $S$ and every ramified place of $F/\Q$, we define the \emph{$i$-th Iwasawa cohomology group} of $T$ over $F$ as
\[
 H^i_\Iw(F,S',T)=\varprojlim_j H^i(G_{F\Q_j,S'},T),
\]
where the transition maps are corestriction and $S'$ on a number field denotes the places over $S'$. Write $H^i_\Iw=H^i_\Iw(\Q,S,T)$ when no ambiguity is possible. We use $\RG_\Iw(F,S',T)$ for the corresponding derived Iwasawa cohomology complex, represented by continuous cohomology with the inverse tautological twist as in Section~\ref{sec:coh}.

For a commutative noetherian ring $B$ and a finite $B$-module $N$, define $N^*=\Hom_B(N,B)$ and
\[
 \bid{B}{j}N=(\textstyle\bigwedge_B^j N^*)^*,\qquad j\geq 1.
\]
The star is taken over the indicated ring in both occurrences. For $j=0$ we set both the exterior power and the exterior bidual equal to $B$. For $j>0$, evaluation of a pure wedge on $f_1\wedge\cdots\wedge f_j$ is given by the determinant of the matrix $(f_i(v_l))_{i,l}$. This is the exterior power bidual used in higher-rank Euler system theory \cite{BS,BSS} \footnote{We remark that the evaluation map $\bigwedge_B^jN\to\bid{B}{j}N$ need not be an isomorphism. It is an isomorphism for finite free modules and after a localization whose target ring is a product of fields.}. 

\subsubsection{Euler systems and localized cyclic norm systems}

We now introduce the concept of the \emph{localized cyclic norm system} of rank $j$, which can be regarded as an rank $j$ Euler system localized at the height one prime $(\varpi)$ of $\Lambda$. 

\begin{definition}[Admissible pair]
Let $\ell$ be a prime number and $n \geq 1$ be an integer. We call the pair $(\ell,n)$ \emph{admissible}, if $\ell\notin S$ and $\ell\equiv1\pmod{p^n}$. 
\end{definition}

Let $F_{\ell,n}$ be the unique subfield of $\Q(\mu_\ell)$ of degree $p^n$. Put $G_{\ell,n}=\Gal(F_{\ell,n}/\Q)$ and $S_\ell=S\cup\{\ell\}$. This field is totally ramified at $\ell$ and disjoint from $\Q_\infty$, since the latter is unramified at $\ell$. Define
\[
 R_{\ell,n}=D[G_{\ell,n}],\qquad H_{\ell,n}=H^1_\Iw(F_{\ell,n},S_\ell,T)\otimes_\Lambda D,
\]
and also
\[
 H=H^1_\Iw\otimes_\Lambda D,\qquad Y=H^2_\Iw\otimes_\Lambda D.
\]
We will prove that $H$ is free and construct an integral map
\begin{equation}\label{eq:corj}
 \cor_{\ell,n}^{(j)}:\bid{R_{\ell,n}}{j} H_{\ell,n}\longrightarrow \bigwedge_D^j H.
\end{equation}
Its rationalization is the $j$-th exterior power of corestriction, understood with respect to the group-ring augmentation. The comparison from support $S_\ell$ to $S$ is canonical after localization.

\begin{definition}[Localized cyclic norm system]\label{def:norm}
A nonzero \emph{localized cyclic norm system} of rank $j\geq1$ consists of a nonzero element $z\in\bigwedge_D^jH$, called the \emph{base class}, and, for every admissible pair $(\ell,n)$, a class $z_{\ell,n}\in\bid{R_{\ell,n}}{j}H_{\ell,n}$ such that
\begin{equation}\label{eq:normrel}
 \cor_{\ell,n}^{(j)}(z_{\ell,n})=a_{\ell,n}z,\qquad a_{\ell,n}\in D^\times.
\end{equation}
For fixed $z$ this condition says precisely that $z$ belongs to the intersection of the images of \eqref{eq:corj}. Indeed the domain is a $D$-module via $D\hookrightarrow R_{\ell,n}$, so one can absorb $a_{\ell,n}^{-1}$ into the auxiliary class. Allowing unit multiples makes it possible to use the usual Euler factors directly.
\end{definition}

In particular, an integral Euler system at Iwasawa level supplies such a system if it is defined over the indicated fields and its norm relations have the usual Euler factors. More precisely, assume one has classes
\[
 \mathbf c_\Q\in\bid{\Lambda}{j}H^1_\Iw,\qquad
 \mathbf c_{\ell,n}\in\bid{\Lambda[G_{\ell,n}]}{j}H^1_\Iw(F_{\ell,n},S_\ell,T)
\]
whose rational exterior power corestrictions equal $P_\ell([\ell]^{-1})\mathbf c_\Q$, after the natural change of support, for polynomials $P_\ell(X)\in\OO[X]$ of constant term $1$. One may use, for example, the Euler polynomial $\det(1-X\Fr_\ell^{-1}\mid T^\dagger)$ in a dual-representation convention; the theorem applies to any norm convention with the stated constant-term property (and equally to $[\ell]$ in place of its inverse). For more details comparing the classical Euler system with the localized cyclic norm system can be found in Section \ref{sec:classical-to-cyclic}.

\subsection{Main theorems}
We call the assertion $\rank_\Lambda H^2_\Iw=0$ the \emph{weak Leopoldt property} for $T$ in the cyclotomic tower. Here the rank of a finite module over a domain is the dimension after extension to its fraction field. For a finite-length $D$-module $N$ we denote its composition length by $\length_D N$. Its zeroth Fitting ideal $\Fitt_D^0(N)$ is the ideal of maximal target-size minors in a finite presentation, with $\Fitt_D^0(0)=D$. Smith normal form gives $\Fitt_D^0(N)=(\varpi^{\length_D N})$. Put
\begin{equation}\label{eq:depth}
 d_e(n)=\min_{0\leq s\leq n}\{e(n-s)+p^s-1\}.
\end{equation}
The inequalities $n\leq d_e(n)\leq en$ follow from $p^s-1\geq s$ and the term $s=0$. If $e\leq p-1$, then $p^s-1\geq(p-1)s\geq es$, and hence $d_e(n)=en$.

\begin{maintheorem}[Weak Leopoldt property]\label{thm:WL}
Assume that $\overline T$ is absolutely irreducible over $\F$. If a nonzero localized cyclic norm system (in the sense of Definition \ref{def:norm}) of any positive rank $j$ exists, then $H^2_\Iw$ is a torsion $\Lambda$-module and $\rank_\Lambda H^1_\Iw=r$. In particular $j\leq r$.
\end{maintheorem}

\begin{maintheorem}[Optimal determinant corestriction]\label{thm:corestr}
Assume that $\overline T$ is absolutely irreducible, that $r\geq1$, and that $H^2_\Iw$ is $\Lambda$-torsion. Put $b=\length_DY$ and
\[
 \mathcal N_{\ell,n}^{(r)} :=\im\left(\cor_{\ell,n}^{(r)}:\bid{R_{\ell,n}}{r}H_{\ell,n}\to\bigwedge_D^rH\right).
\]
Then $H$ is free of rank $r$ and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every admissible pair,
\[
 \varpi^{\min(b,en)}\bigwedge_D^rH\subseteq\mathcal N_{\ell,n}^{(r)}.
\]
\item For every $m\geq1$, infinitely many $\ell\notin S$, $\ell\equiv1\pmod{p^m}$, satisfy, simultaneously for $1\leq n\leq m$,
\[
 \mathcal N_{\ell,n}^{(r)}\subseteq\varpi^{\min(b,d_e(n))}\bigwedge_D^rH.
\]
In particular, for these primes equality with $\varpi^b\bigwedge_D^rH$ holds whenever $d_e(n)\geq b$ and $1\leq n\leq m$.
\item One has the canonical equality of lattices
\[
 \bigcap_{\ell,n}\mathcal N_{\ell,n}^{(r)}=\Fitt_D^0(Y)\bigwedge_D^rH.
\]
\item If $e\leq p-1$, then for every $n\geq1$,
\[
 \max_{\ell\equiv1\,({\rm mod}\,p^n),\ \ell\notin S}\length_D\left(\bigwedge_D^rH/\mathcal N_{\ell,n}^{(r)}\right)=\min(b,en),
\]
and the maxima for $1\leq n\leq m$ can be realized by the same prime $\ell$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Euler system divisibility]\label{thm:main}
Assume that $\overline T$ is absolutely irreducible and $r\geq1$. Let $z$ be the base class of a nonzero integral localized cyclic norm system of rank $r$. Then $H^2_\Iw$ is $\Lambda$-torsion, $H$ is free of rank $r$, and
\begin{equation}\label{eq:mainlength}
 \length_D\left(\bigwedge_D^rH/Dz\right)\geq\length_DY.
\end{equation}
Equivalently, $z\in\Fitt_D^0(Y)\bigwedge_D^rH$. If $z$ is the localization of a class $\mathbf c_\Q\in\bid{\Lambda}{r}H^1_\Iw$ as above, this gives
\begin{equation}\label{eq:mainchar}
 \Char_\Lambda\left(\frac{\bid{\Lambda}{r}H^1_\Iw}{\Lambda\mathbf c_\Q}\right)D
 \subseteq\Char_\Lambda(H^2_\Iw)D.
\end{equation}
Under the rational determinant identification
\[
 \vartheta:\det_D^{-1}(\RG_\Iw(\Q,S,T)\otimes_\Lambda D)\otimes_D K\xrightarrow{\sim}\bigwedge_K^r(H\otimes_DK),
\]
the element $\vartheta^{-1}(z)$ lies in the integral determinant line $\det_D^{-1}(\RG_\Iw(\Q,S,T)\otimes_\Lambda D)$.
\end{maintheorem}

\subsection{Structure of the proof}
Over $D$ the global cohomology complex has a two-term Smith presentation. The zero rows of its differential count the free rank of $Y$. At a cyclic auxiliary level a lift of such a row is divisible by $u=\delta-1$, where $\delta$ generates the cyclic group. The norm element annihilates $u$, and its augmentation is $p^n$. This forces the contraction of every norm class by the derivative of the row to be divisible by $p^n$. By varying the prime we can choose that derivative to detect the first nonzero coefficient of any given positive-degree class. Taking $n$ sufficiently large rules out a zero row.

When $Y$ is torsion, the nonzero Smith entries contribute a product generating $\Fitt_D^0(Y)$. Contraction by all rows produces a class in the auxiliary exterior bidual with exactly this augmentation. For the opposite bound one contracts an arbitrary top-degree class down to a vector and controls its augmentation by normalized maximal minors. The same choice of prime works at several depths because the first-order deformation only sees the cyclic quotient of order $p$.

The arithmetic choice of prime uses the scalar cochains and commutators of \cite[\S4]{OAI} and \cite[\S4]{FW}. The cyclotomic variable separates the residual representation from its Tate dual, even when the underlying finite representations are isomorphic. It also provides an initial Frobenius coset on which the deformation can be evaluated. Absolute irreducibility enters when we prove simultaneous density for cocycles with values in the two twisted modules. We emphasis that construction of a nonzero Euler system and comparison with analytic periods are separate arithmetic inputs which we shall not deal with in this article.

\subsection{Organization of the paper}
Section~\ref{sec:algebra} is purely algebraic. We establish the algebraic calculation of corestriction images in exterior biduals over cyclic group rings, including the zero-row obstruction and the determinant bound. In Section~\ref{sec:coh}, we construct the localized Iwasawa cohomology complexes and relates their minimal presentations to the global and auxiliary cohomology groups. Section~\ref{sec:bockstein} studies the first-order Bockstein maps and proves that suitable auxiliary primes can be chosen by the cocycle-density and Chebotarev arguments. 

In Section~\ref{sec:mainproof}, we combine these ingredients to prove the weak Leopoldt property from a nonzero cyclic norm system, the optimal determinant corestriction formula, and the Euler system divisibility as main theorems of this article. 

In Section~\ref{sec:allprimes}, we consider the application of the Euler system argument in this article to cyclotomic Iwasawa main conjectures, incorporating the height-one primes other than $(\varpi)$. Then we compare the formulation of the cyclotomic Iwasawa main conjecture in terms of Euler systems with that in terms of $p$-adic $L$-functions when the $p$-adic Galois representation is $p$-ordinary. In the end, we give the improvement of the main theorem in \cite{Xu} on the cyclotomic Iwasawa main conjecture for $p$-ordinary modular forms.

\subsection*{Acknowledgements}
This work was carried out during the author's postdoctoral appointment at the University of Vienna under the supervision of Professor Harald Grobner and the co-supervision of Professor Adel Betina, to whom we would like to express our sincere gratitude for their support and guidance. This work (together with the author's postdoctoral position) is supported by the \emph{FWF Principal Investigator Project (PAT-2584625): Eigenvarieties and $p$-adic $L$-functions}.

\subsection*{AI disclosure}
Under the author's direction, OpenAI's ChatGPT assisted in developing some of the arguments in this article, drawing on \cite{OAI,FW}. ChatGPT also assisted in checking intermediate steps and preparing the manuscript. The author reviewed the arguments and takes responsibility for the final text.

\section{Classical Euler systems and cyclic norm systems}
\label{sec:classical-to-cyclic}

We use the classical definition of an Euler system in \cite[Chapter II, Definition 1.1]{Ru}, also cited as Definition 2.1.1, and its exterior-bidual generalization in \cite[\S2.2, Definition 2.3]{BS} in higher ranks, together wit the definition of Burns–Sakamoto–Sano [BSS, Definition 6.1], with the norm convention explained in [BSS, Remark 6.2]. \footnote{The convention in \cite{BS} places the classes in the cohomology of the Tate dual of the representation used to define the Euler polynomials. Thus, to obtain classes with coefficients in our $T$, their coefficient representation is $T^\dagger$. The convention of \cite[\S6.1]{BSS} places the classes directly in the cohomology of $T$.} Throughout this article, we assume that $\overline{T}$ is absolutely irreducible and $r \geq 1$.

\subsection{Fields, Frobenius and Euler polynomials}

Let $\mathscr K/\Q$ be an abelian pro-$p$ extension containing $\Q_\infty$ and, for every prime $\ell\notin S$, the maximal $p$-power subextension of $\Q(\mu_\ell)/\Q$. In particular, $\mathscr K$ contains every field $F_{\ell,n}$ used in Definition~\ref{def:norm}. Write $\Omega(\mathscr K)$ for its finite subextensions over $\Q$. For $E\in\Omega(\mathscr K)$ put
\[
 \Delta_E=\Gal(E/\Q),\qquad
 S(E)=S\cup S_{\mathrm{ram}}(E/\Q),\qquad
 H_E=H^1(G_{E,S(E)},T).
\]
Here $S_{\mathrm{ram}}(E/\Q)$ is the set of rational primes ramified in $E$. The finite part of $S$ plays the role of the primes dividing the exceptional ideal in Rubin's definition.

For $\ell\notin S$, choose arithmetic Frobenius $\Fr_\ell$ and define
\[
 P_\ell(X)=
 \det_{\OO}\!\left(1-X\Fr_\ell^{-1}\mid T^\dagger\right)
 \in\OO[X].
\]
The representation $T^\dagger$ is unramified at $\ell$, so this polynomial is independent of the Frobenius lift. Its constant term is $1$. When $\ell$ is unramified in $E/\Q$, let $\sigma_{\ell,E}\in\Delta_E$ be arithmetic Frobenius. The expression $P_\ell(\sigma_{\ell,E}^{-1})$ means evaluation of this polynomial in $\OO[\Delta_E]$. The Frobenius used to form its coefficients acts on $T^\dagger$, whereas the argument $\sigma_{\ell,E}^{-1}$ acts through the field extension.

\subsection{Higher-rank Euler systems} \label{sec:higher-rank-ES}

In rank one, the classical data consist of classes $c_E\in H^1(E,T)$ satisfying the corestriction relations of \cite[Chapter II, Definition 1.1]{Ru}. We use their realization in $H_E$. For classical Euler systems over the extension $\mathscr K$ above, this ramification property follows from the universal-norm argument for the canonical local conditions, as recorded in \cite[\S6.2, Lemma 6.6]{BSS}. At a place outside $S(E)$ the lattice is unramified, and the canonical local condition is the unramified condition for lattice-valued cohomology.

For a finite set \(U\supseteq S(E')\) and an inclusion \(E\subseteq E'\) in \(\Omega(\mathscr K)\), ordinary corestriction induces a map
\[
\operatorname{cor}_{E'/E,U}\colon
H^1(G_{E',U},V)\longrightarrow H^1(G_{E,U},V).
\]
It is semilinear for the quotient map
\[
L[\Delta_{E'}]\longrightarrow L[\Delta_E].
\]
For \(s\geq1\), let
\[
\operatorname{cor}^{(s)}_{E'/E,U}\colon
\bigwedge_{L[\Delta_{E'}]}^s H^1(G_{E',U},V)
\longrightarrow
\bigwedge_{L[\Delta_E]}^s H^1(G_{E,U},V)
\]
be the induced exterior-power map, characterized by
\[
x_1\wedge\cdots\wedge x_s
\longmapsto
\operatorname{cor}_{E'/E,U}(x_1)\wedge\cdots\wedge
\operatorname{cor}_{E'/E,U}(x_s).
\]
These maps are transitive in towers. Since \(L[\Delta_E]\) is a product of fields, the integral exterior bidual embeds naturally in the rational exterior power,
\[
\bigcap_{\mathcal O[\Delta_E]}^s H_E
\hookrightarrow
\bigwedge_{L[\Delta_E]}^s H^1(G_{E,S(E)},V).
\]
An \emph{integral Euler system of rank \(s\)} is a family
\[
c_E\in\bigcap_{\mathcal O[\Delta_E]}^s H_E
\qquad(E\in\Omega(\mathscr K))
\]
such that, for every \(E\subseteq E'\),
\begin{equation} \label{eq:classical-es-relation}
\operatorname{cor}^{(s)}_{E'/E,S(E')}(c_{E'})
=
\left(
\prod_{\ell\in S(E')\setminus S(E)}
P_\ell(\sigma_{\ell,E}^{-1})
\right)
\iota_{E,S(E')}^{(s)}(c_E)  \quad \text{ in }
\bigwedge_{L[\Delta_E]}^s H^1(G_{E,S(E')},V).
\end{equation}
Here \(\iota_{E,S(E')}^{(s)}\) is induced by enlargement of support: see the norm convention of \cite[Definition 6.1]{BSS}.

Fix an admissible pair $(\ell,n)$ and put $E_m=F_{\ell,n}\Q_m$. Since $p\in S$, adjoining the next cyclotomic layer introduces no prime outside the existing support. Therefore \eqref{eq:classical-es-relation} gives
\begin{equation}\label{eq:vertical-es}
 \cor_{E_{m+1}/E_m}^{(s)}(c_{E_{m+1}})=c_{E_m},
 \qquad
 \cor_{\Q_{m+1}/\Q_m}^{(s)}(c_{\Q_{m+1}})=c_{\Q_m}.
\end{equation}
On the other hand, $S(E_m)\setminus S(\Q_m)=\{\ell\}$, and hence
\begin{equation}\label{eq:horizontal-es}
 \cor_{E_m/\Q_m}^{(s)}(c_{E_m})
 =
 P_\ell(\sigma_{\ell,m}^{-1})\,
 \iota_{\ell,m}^{(s)}(c_{\Q_m}),
\end{equation}
where $\sigma_{\ell,m}$ denotes arithmetic Frobenius in $\Gal(\Q_m/\Q)$ and $\iota_{\ell,m}^{(s)}$ is induced by enlargement from $S$ to $S_\ell$. The product in the Euler-system relation is indexed by newly ramified rational primes. Consequently the multiplier in \eqref{eq:horizontal-es} contains a single factor $P_\ell$, for every $n$ and $s$.

If the Euler system is initially specified at the maximal $p$-power subfield $F_{\ell,v_p(\ell-1)}$, its classes at $F_{\ell,n}\Q_m$ are obtained by corestriction. For two positive depths at $\ell$ the sets of ramified primes agree, so the corresponding transition relation has multiplier $1$. Transitivity of corestriction then gives \eqref{eq:horizontal-es} at every depth.

\subsection{Passage to exterior biduals of Iwasawa cohomology}

In rank one, \eqref{eq:vertical-es} directly defines elements of the inverse limits that constitute Iwasawa cohomology. For higher rank we use the following comparison. The proof gives the required integral maps before localization.

\begin{lemma}
\label{lem:bidual-iwasawa-comparison}
Assume $H^0(\Q,\overline T)=0$. Let $F/\Q$ be a finite abelian $p$-extension contained in $\mathscr K$, disjoint from $\Q_\infty$, and let $U$ contain $S(F)$. Set
\[
 G=\Gal(F/\Q),\qquad
 \Gamma_m=\Gal(\Q_m/\Q),\qquad
 A_F=\Lambda[G],\qquad
 A_{F,m}=\OO[G\times\Gamma_m].
\]
For every $s\geq1$ there is a canonical isomorphism
\begin{equation}\label{eq:bidual-iwasawa-comparison}
 \bid{A_F}{s}H^1_\Iw(F,U,T)
 \xrightarrow{\ \sim\ }
 \varprojlim_m
 \bid{A_{F,m}}{s}H^1(G_{F\Q_m,U},T),
\end{equation}
where the transition maps on the right are the integral restrictions of the rational exterior-power corestrictions defined in Section \ref{sec:higher-rank-ES}. These integral restrictions are constructed in the proof. The isomorphism is compatible with corestriction in $F$ and with enlargement of $U$.
\end{lemma}

\begin{proof}
Let $\Psi_F:G_{\Q,U}\to G\times\Gamma$ be the natural quotient and consider the compact-coefficient complex
\[
 C_F=\RG\!\left(
 G_{\Q,U},
 T\otimes_\OO A_F(\Psi_F^{-1})
 \right).
\]
By the perfection and derived base-change results used in Section~\ref{sec:coh}, this is a perfect $A_F$-complex. The ring $A_F$ is local, with residue field $\F$, and its derived closed fibre is $\RG(G_{\Q,U},\overline T)$. This fibre has cohomology only in degrees one and two, by the assumed vanishing of invariants and global $p$-cohomological dimension two. Minimal cancellation therefore gives a finite free model
\[
 C_F\simeq[P\xrightarrow{B}Q]
\]
in degrees one and two. Its reduction through $A_F\to A_{F,m}$ represents $\RG(G_{F\Q_m,U},T)$ by derived base change and Shapiro. Thus
\[
 H^1_\Iw(F,U,T)=\ker B,\qquad
 H^1(G_{F\Q_m,U},T)=\ker B_m.
\]
Write $\beta_i$ for the rows of $B$ and $\beta_{i,m}$ for their reductions.

We first justify the description of the exterior bidual as alternating cycles over $A_F$. The coefficient-of-identity pairing gives
\[
 \Hom_{A_F}(N,A_F)\simeq\Hom_\Lambda(N,\Lambda)
\]
for every finite $A_F$-module $N$. After localizing $\Lambda$ at any height-one prime $\mathfrak q$, the proof of Lemma~\ref{lem:cycles} applies to $\Lambda_{\mathfrak q}[G]$. Its ingredients are that the base is a DVR, that the coefficient pairing is perfect, and that the generic group algebra is a product of fields. They apply to every finite abelian $G$. Hence, at every such prime, the exterior bidual is identified with the simultaneous kernel of the row contractions.

These local identifications give the same identification over $\Lambda$. To see this explicitly, first identify the two modules over $\Frac(\Lambda)$ using semisimplicity of $\Frac(\Lambda)[G]$. An element of the exterior bidual is integral in the ambient exterior power after localization at every $\mathfrak q$. Its coordinates therefore belong to
\[
 \bigcap_{\operatorname{ht}(\mathfrak q)=1}
       \Lambda_{\mathfrak q}=\Lambda,
\]
because $\Lambda$ is normal. Conversely, an integral alternating cycle defines a rational functional on the exterior power of $(\ker B)^*$. Each value of this functional belongs to $A_{F,\mathfrak q}$ for every $\mathfrak q$, by the localized assertion. Since $A_F$ is finite free over $\Lambda$, the intersection of these lattices is $A_F$. Thus the functional is integral. We obtain
\begin{equation}\label{eq:iwasawa-alternating-cycles}
 \bid{A_F}{s}\ker B
 =
 \left\{
 x\in\bigwedge_{A_F}^sP:
 \iota_{\beta_i}(x)=0\ \text{for every }i
 \right\}.
\end{equation}

The same argument over the DVR $\OO$ gives
\[
 \bid{A_{F,m}}{s}\ker B_m
 =
 \left\{
 x_m\in\bigwedge_{A_{F,m}}^sP_m:
 \iota_{\beta_{i,m}}(x_m)=0\ \text{for every }i
 \right\},
 \qquad P_m=P\otimes_{A_F}A_{F,m}.
\]
Consider the coefficient projection $\pi_m\colon A_{F,m+1}\rightarrow A_{F,m}$. The chosen free model satisfies
\[
P_m=P_{m+1}\otimes_{A_{F,m+1}}A_{F,m},
\qquad
B_m=\pi_m(B_{m+1}).
\]
Coefficient projection on ambient exterior powers commutes with every row contraction. It therefore restricts to an integral map
\[
\nu_m^{(s)}\colon
\bigcap_{A_{F,m+1}}^s
H^1(G_{F\mathbf Q_{m+1},U},T)
\longrightarrow
\bigcap_{A_{F,m}}^s
H^1(G_{F\mathbf Q_m,U},T).
\]
After tensoring with \(L\), the group algebras are semisimple. Consequently \(L[G\times\Gamma_m]\) is flat over \(L[G\times\Gamma_{m+1}]\), and passage to the kernel of the differential commutes with this coefficient projection. Under Shapiro’s lemma, the resulting map on first cohomology is ordinary corestriction. Thus
\[
\nu_m^{(s)}\otimes_{\mathcal O}L
=
\operatorname{cor}^{(s)}_{F\mathbf Q_{m+1}/F\mathbf Q_m,U}.
\]
This proves that the rational map preserves the indicated integral exterior biduals. Since the target exterior bidual is \(\mathcal O\)-torsion-free, an integral restriction with this rationalization is unique. Hence \(\nu_m^{(s)}\) is independent of the chosen free model. Transitivity follows from transitivity of rational exterior-power corestriction and the same torsion-freeness argument.

Choose a basis of $P$. The equality $A_F=\varprojlim_m A_{F,m}$ identifies
\[
 \bigwedge_{A_F}^sP
 =
 \varprojlim_m\bigwedge_{A_{F,m}}^sP_m .
\]
Under this identification a compatible family satisfies every finite-level row-contraction equation precisely when its limit satisfies the corresponding equation over $A_F$. Taking simultaneous kernels proves \eqref{eq:bidual-iwasawa-comparison}.

The construction is natural in morphisms of the cohomology complexes. On finite free representatives such morphisms carry cycles to cycles and commute with coefficient projection. This proves compatibility with corestriction and support enlargement, as well as independence of the chosen representative.
\end{proof}

\begin{remark}
The hypothesis of Lemma~\ref{lem:bidual-iwasawa-comparison} holds under absolute irreducibility of $\overline T$ and $r\geq1$. Indeed, a nonzero invariant vector in an irreducible representation would force $\overline T$ to be the one-dimensional trivial representation. Since $p$ is odd, the dimensions of the complex-conjugation eigenspaces are preserved by reduction, and the trivial representation has negative eigenspace of dimension zero.
\end{remark}

Apply the lemma first with $F=\Q$ and $U=S$, and then with $F=F_{\ell,n}$ and $U=S_\ell$. The compatible families in \eqref{eq:vertical-es} give
\[
 \mathbf c_\Q\in
 \bid{\Lambda}{s}H^1_\Iw(\Q,S,T),
 \qquad
 \mathbf c_{\ell,n}\in
 \bid{\Lambda[G_{\ell,n}]}{s}
 H^1_\Iw(F_{\ell,n},S_\ell,T).
\]
The compatible Frobenius elements $\sigma_{\ell,m}$ define $[\ell]\in\Gamma$. Taking the inverse limit in \eqref{eq:horizontal-es} therefore gives
\begin{equation}\label{eq:iwasawa-es-relation}
 \cor_{\ell,n,\Iw}^{(s)}(\mathbf c_{\ell,n})
 =
 P_\ell([\ell]^{-1})\,
 \iota_{\ell,\Iw}^{(s)}(\mathbf c_\Q)
\end{equation}
in the exterior bidual of $H^1_\Iw(\Q,S_\ell,T)$.

\subsection{Localization and the cyclic norm system}

\begin{proposition}[Euler systems give cyclic norm systems]
\label{prop:classical-to-cyclic}
Assume $H^0(\Q,\overline T)=0$. Let $(c_E)_E$ be an integral Euler system of rank $s\geq1$ as in Section \ref{sec:higher-rank-ES}. Suppose that its base cyclotomic family $(c_{\Q_m})_m$ is nonzero. Then the classes obtained from \eqref{eq:bidual-iwasawa-comparison} and localization at $(\varpi)$ form a nonzero integral localized cyclic norm system of rank $s$, with
\[
 z=\mathbf c_\Q\otimes1,\qquad
 z_{\ell,n}=\mathbf c_{\ell,n}\otimes1,\qquad
 a_{\ell,n}=P_\ell([\ell]^{-1}).
\]
In particular, under absolute irreducibility of $\overline{T}$ and $r\geq1$, a classical integral Euler system with a nonzero base satisfies the input of Theorem~\ref{thm:WL}. When $s=r$, it satisfies the input of Theorem~\ref{thm:main}.
\end{proposition}

\begin{proof}
For a multiplicative subset $\mathcal S$ of a noetherian ring $B$ and a finite $B$-module $N$, finite presentation gives
\[
 \mathcal S^{-1}\Hom_B(N,B)
 \simeq
 \Hom_{\mathcal S^{-1}B}
       (\mathcal S^{-1}N,\mathcal S^{-1}B).
\]
Exterior powers also commute with localization. Applying these facts twice to the definition of the exterior bidual gives
\[
 \left(\bid{B}{s}N\right)\otimes_B\mathcal S^{-1}B
 \simeq
 \bid{\mathcal S^{-1}B}{s}
       (\mathcal S^{-1}N).
\]
Consequently the localized classes have the required ambient modules
\[
 z\in\bigwedge_D^sH,\qquad
 z_{\ell,n}\in\bid{R_{\ell,n}}{s}H_{\ell,n}.
\]
Here we used freeness of $H$ from Lemma~\ref{lem:minimal}. The exterior bidual over the domain $\Lambda$ is torsion-free, being a module of homomorphisms into $\Lambda$. Thus the nonzero class $\mathbf c_\Q$ remains nonzero after localization.

By Lemma~\ref{lem:basechange}, enlargement of support from $S$ to $S_\ell$ becomes a canonical isomorphism after localization at $(\varpi)$. Under this isomorphism the localized map in \eqref{eq:iwasawa-es-relation} is $\cor_{\ell,n}^{(s)}$. Both maps have the same rational exterior-power corestriction, and their target is torsion-free. Therefore
\[
 \cor_{\ell,n}^{(s)}(z_{\ell,n})
 =
 P_\ell([\ell]^{-1})z.
\]

It remains to verify the unit condition. Write $[\ell]=\gamma^a$ with $a\in\Z_p$. One has $a\ne0$, since otherwise the positive rational integer $\ell$ would be a root of unity in $\Z_p^\times$. If $a=p^v a_0$ with $a_0\in\Z_p^\times$, then
\[
 (1+t)^a
 =
 1+\overline{a_0}t^{p^v}
   +\text{terms of higher degree}
 \quad\text{in }\F[[t]].
\]
The same calculation for every nonzero integer multiple of $a$ shows that the reduction of $[\ell]$ has infinite multiplicative order. Every nonzero element algebraic over the finite field $\F$ has finite multiplicative order, so this reduction and its inverse are transcendental over $\F$. Since $\overline{P_\ell}(0)=1$, the polynomial $\overline{P_\ell}$ is nonzero and
\[
 \overline{P_\ell}\bigl(\overline{[\ell]}^{-1}\bigr)\ne0
 \quad\text{in }k=\F((t)).
\]
Hence $P_\ell([\ell]^{-1})\in D^\times$, proving the cyclic norm relation.
\end{proof}

\begin{remark}[Nonvanishing and the information retained]
The required nonvanishing means that $c_{\Q_m}\ne0$ for at least one $m$. By \eqref{eq:bidual-iwasawa-comparison}, this is equivalent to $\mathbf c_\Q\ne0$. Nonvanishing of an Euler-system class at a field outside the base cyclotomic tower does not by itself establish this condition.

The cyclic norm system retains the classes over $\Q_\infty$ and the single-prime towers $F_{\ell,n}\Q_\infty$, together with their norm relations after localization. A classical Euler system supplies further classes over composita and relations between different auxiliary primes. Definition~\ref{def:norm} uses only the single-prime consequences. Since $a_{\ell,n}$ is a unit, replacing $z_{\ell,n}$ by $a_{\ell,n}^{-1}z_{\ell,n}$ gives a class whose corestriction is exactly $z$.

The unit calculation takes place in $D$. At another height-one prime, an Euler factor can contribute a nonzero valuation. For example, when $T=\Z_p(1)$ one has $P_\ell(X)=1-X$, and $1-[\ell]^{-1}$ belongs to $(t)$ while being a unit at $(p)$. Accordingly, the global characteristic-ideal comparison in Section~\ref{sec:allprimes} retains these Euler factors and the specified support.
\end{remark}

\section{Algebra over cyclic group rings}\label{sec:algebra}

In this section, let $D$ be any characteristic-zero discrete valuation ring of residue characteristic $p$, uniformizer $\varpi$, residue field $k$, fraction field $K$, and ramification index $e=v_\varpi(p)$. Let $G=\langle\delta\rangle$ be cyclic of order $p^n$, $n\geq1$. 

Write $R=D[G]$, $u=\delta-1$, $\mathcal N_G=\sum_{\sigma\in G}\sigma$, and $\aug:R\to D$ for the augmentation map. An element $r \in R$ is said to have \emph{zero augumentation} if $r \in \ker(\aug)$. Since $R$ is finite over $D$ and its closed fibre is $k[u]/(u^{p^n})$, it is local with maximal ideal $(\varpi,u)$. With $\mathscr S=D[u]_{(\varpi,u)}$ and $q_n=(1+u)^{p^n}-1$, we have
\begin{equation}\label{eq:cycring}
 R=\mathscr S/(q_n),\qquad \mathcal N_G=q_n/u\quad\text{in }R.
\end{equation}
Indeed, $D[u]/(q_n)$ is already local, so the indicated localization leaves it unchanged. The coefficient of the identity provides a perfect $D$-bilinear form $(a,b)\mapsto [1](ab)$ on $R$: in the basis $G$ its matrix is the permutation matrix of inversion. Hence $R\simeq\Hom_D(R,D)$ as $R$-modules, where the action on the right is $(a\phi)(b)=\phi(ab)$.

\subsection{Exterior biduals and augmentation}
Let $P=R^N$, $Q=R^M$ and let $B:P\to Q$ be an arbitrary $R$-linear map, regarded as an $R$-coefficient matrix. Set $J_B=\ker B$. Denote the rows of $B$ by $\beta_1,\ldots,\beta_M\in P^*=\Hom_R(P,R)$. For a linear form $\alpha\in P^*$, the \emph{interior multiplication operator} is defined by
\[
 \iota_\alpha(v_1\wedge\cdots\wedge v_j)=\sum_{i=1}^j(-1)^{i-1}\alpha(v_i)v_1\wedge\cdots\wedge\widehat v_i\wedge\cdots\wedge v_j.
\]
For $j=1$, the target is $R$. These operators anticommute and satisfy $\iota_\alpha^2=0$, as is checked by expanding on pure wedges.

\begin{lemma}\label{lem:cycles}
For every $j\geq1$ the natural map induced by inclusion $J_B\hookrightarrow P$ is injective and identifies
\begin{equation}\label{eq:cycles}
 \bid{R}{j}J_B=\{z\in\textstyle\bigwedge_R^j P:\iota_{\beta_i}(z)=0\text{ for every }i\}.
\end{equation}
\end{lemma}
\begin{proof}
The quotient $P/J_B\simeq\im B$ is a submodule of the finite free $D$-module $Q$, hence finite free over $D$. The sequence $0\to J_B\to P\to\im B\to0$ is therefore split exact as $D$-modules. The coefficient pairing above gives, for any $R$-module $N'$, an isomorphism $\Hom_R(N',R)\simeq\Hom_D(N',D)$ by adjunction, explicitly sending $f$ to $[1]\circ f$. Its inverse sends a $D$-linear form $g$ to $x\mapsto\sum_{\sigma\in G}g(\sigma^{-1}x)\sigma$. Thus $P^*\to J_B^*$ is surjective. Exterior powers preserve surjections, so dualizing $\bigwedge_R^jP^*\twoheadrightarrow\bigwedge_R^jJ_B^*$ gives the asserted injection into $\bigwedge_R^jP$ via the perfect exterior pairing on $P$.

Every row $\beta_i$ maps to zero in $J_B^*$. Hence the image annihilates all exterior products $\beta_i\wedge\xi$ with $\xi\in\bigwedge_R^{j-1}P^*$. Since contraction is adjoint to exterior multiplication and the pairing for $P$ is perfect, the image lies in the right side of \eqref{eq:cycles}.

Conversely, suppose $z$ lies in that right side. After inverting $\varpi$ the ring $K[G]$ is a product of fields, by characteristic zero and commutativity of $G$. On each field factor, the annihilator of $\ker B_K$ in $P_K^*$ is the span of the rows of $B_K$ (subscript $K$ denotes tensoring over $D$ with $K$). Choose a basis of $P_K$ adapted to $\ker B_K$. Contraction with the coordinate functionals on its complement kills precisely the wedges involving no complementary basis vector. This identifies the simultaneous kernel of the row contractions with $\bigwedge_{K[G]}^j\ker B_K$, even if the dimension of $\ker B_K$ differs among factors. Therefore $z_K$ annihilates the kernel of $\bigwedge_{K[G]}^jP_K^*\to\bigwedge_{K[G]}^j(\ker B_K)^*$. Localization commutes with the Hom and exterior powers in question because the modules are finitely presented. For any element of the corresponding integral kernel its evaluation under $z$ is thus zero in $K[G]$; it is zero in $R$ because $R$ is $D$-torsion-free. It follows that $z$ defines an $R$-linear functional on $\bigwedge_R^jJ_B^*$, as required.
\end{proof}

Put $B_0=\aug(B)$, $P_0=D^N$, and $J_0=\ker B_0$. The kernel $J_0$ is a direct summand of $P_0$, because the quotient $\im B_0$ is free over $D$. Applying augmentation to the coordinates of the ambient exterior power commutes with contraction. Lemma~\ref{lem:cycles}, or the same linear algebra over $D$, now gives an integral map
\begin{equation}\label{eq:augj}
 \aug^{(j)}:\bid{R}{j}J_B\longrightarrow\bigwedge_D^jJ_0.
\end{equation}
After extension to $K$, this is the exterior power of the natural map $J_{B,K}\to J_{0,K}$ induced by augmentation: it is the projection onto the trivial-character component, with the identification of that component provided by the matrix $B_0$. In particular this description involves augmentation, not a division of augmentation by $|G|$.

\subsection{The zero-row obstruction}\label{sec:zerorow}
\begin{lemma}\label{lem:zero}
Suppose that one row $\beta$ of $B$ has zero augmentation. Write $\beta=u\eta$ with $\eta\in P^*$, and let $\eta_0=\aug(\eta)$. For all $z\in\bid{R}{j}J_B$ one has
\begin{equation}\label{eq:zero}
 \iota_{\eta_0}\bigl(\aug^{(j)}z\bigr)\in p^n\bigwedge_D^{j-1}P_0.
\end{equation}
The row $\eta_0\bmod\varpi$ is the corresponding row of the first-order coefficient $[u]B\bmod\varpi$, independent of the choice of $\eta$ or of a polynomial lift of $B$.
\end{lemma}
\begin{proof}
The augmentation ideal of $R$ is $(u)$, giving the factorization. The equation $u\iota_\eta(z)=0$ follows from Lemma~\ref{lem:cycles}. The annihilator of $u$ in $R$ is $D\mathcal N_G$: writing an element as $\sum_{i=0}^{p^n-1} a_i\delta^i$, the equation $(\delta-1)\sum_i a_i\delta^i=0$ says $a_{i-1}=a_i$ with cyclic indices. Thus all coordinates of $\iota_\eta(z)$ are multiples of $\mathcal N_G$. Augmenting, and using $\aug(\mathcal N_G)=p^n$, proves \eqref{eq:zero}. Changing $\eta$ changes each of its coordinates by an element of $D\mathcal N_G$, whose augmentation is divisible by $p^n$ and hence by $\varpi$. Finally, $q_n\in(\varpi,u)^2$ because $q_n$ has no constant term and its linear coefficient is $p^n$. Reducing modulo $(\varpi,u^2)$ therefore defines the first-order coefficient unambiguously, and $\beta=u\eta$ gives the asserted row.
\end{proof}

\subsection{Optimal determinant augmentation in the torsion case}\label{sec:minors}
Fix integers $h\geq1$, $r\geq1$ and $1\leq a_1\leq\cdots\leq a_h$. Let $s_i=\sum_{j=1}^i a_j$ for $0\leq i\leq h$ (with $s_0=0$), and $b=s_h$. Consider $B\in\Mat_{h,h+r}(R)$ such that
\[
 B_0=\aug(B)=[\operatorname{diag}(\varpi^{a_1},\ldots,\varpi^{a_h})\mid0_{h\times r}].
\]
Let $e_1,\ldots,e_{h+r}$ be the standard basis of the ambient free module, so that $J_0=\bigoplus_{j=1}^r De_{h+j}$, and write $\omega_0=e_{h+1}\wedge\cdots\wedge e_{h+r}$. Put $\dot B=[u]B\bmod\varpi$ as in Lemma~\ref{lem:zero}.

\begin{proposition}\label{prop:algebra}
There exists a nonempty Zariski-open subset $\cU\subset\Mat_{h,h+r}(k)$ invariant under multiplication by $k^\times$, depending only on the $a_i$ and $r$, such that the following hold for every $n\geq1$:
\begin{align}
 \aug^{(r)} \left(\bid{R}{r}J_B \right)&\supseteq (\varpi^b,p^n)D\omega_0,\label{eq:lower}\\
 \aug^{(r)} \left(\bid{R}{r}J_B \right)&\subseteq\varpi^{\min(b,d_e(n))}D\omega_0\qquad\text{if }\dot B\in\cU.\label{eq:upper}
\end{align}
Here $d_e(n)$ is given by \eqref{eq:depth}. The bounds coincide whenever $d_e(n)\geq b$, and at every depth if $e\leq p-1$.
\end{proposition}
\begin{proof}[Proof of the lower bound inclusion \eqref{eq:lower}]
The two elements
\[
 \iota_{\beta_h}\cdots\iota_{\beta_1}(e_1\wedge\cdots\wedge e_{h+r}),\qquad\mathcal N_G\omega_0
\]
lie in the simultaneous kernel of the row contractions. For the first element this follows by anticommutation and $\iota_{\beta_i}^2=0$. For the second it follows because the last $r$ entries of every row are in $(u)$ and $u\mathcal N_G=0$. Lemma~\ref{lem:cycles} puts both elements in the bidual. Their augmentations are respectively $\pm\varpi^b\omega_0$ and $p^n\omega_0$. This proves \eqref{eq:lower}.
\end{proof}

For the upper bound inclusion \eqref{eq:upper}, we first give the rank-one calculation, extending \cite[Proposition 2.1]{FW} to a potentially ramified coefficient DVR, and then reduce the higher-rank case to it.

\begin{lemma}\label{lem:minors}
Consider a polynomial matrix 
\begin{equation} \label{eq:augumentation-minors}
A(u)\in\Mat_{h,h+1}(D[u]), \quad \text{with }A(0)=[\operatorname{diag}(\varpi^{a_1},\ldots,\varpi^{a_h})\mid0].
\end{equation}
Let $d(A)$ be its column of signed maximal minors, with $i$-th entry $(-1)^{i-1}\det(A_{\widehat i})$, and let $I_h(A)$ be their ideal in $\mathscr S$. There is a nonempty scalar-invariant Zariski-open subset $\cU_1\subset\Mat_{h,h+1}(k)$ such that, if $[u]A\bmod\varpi\in\cU_1$, then
\begin{align}
 I_h(A)&=(\varpi^{s_h},\varpi^{s_{h-1}}u,\ldots,\varpi^{s_1}u^{h-1},u^h)\supseteq(\varpi,u)^b,\label{eq:minors}\\
 \ker_{\mathscr S} A&=\mathscr S d(A).\label{eq:kerlift}
\end{align}
\end{lemma}
\begin{proof}
The notation $[u^j]$ means extraction of the coefficient of $u^j$ in a polynomial lift. For $0\leq j\leq h$, define the column $w_j=\varpi^{-s_{h-j}}[u^j]d(A)$. A determinant term of degree $j$ uses at least $h-j$ constant entries, necessarily in distinct rows, each one either zero or the designated power $\varpi^{a_i}$. Their product is divisible by $\varpi^{s_{h-j}}$. Hence $w_j$ is integral. If at least one of the chosen nonconstant entries has degree two or greater, then at least $h-j+1$ entries are constant. All $a_i\geq1$, so such terms vanish in $\overline w_j=w_j\bmod\varpi$. The remaining terms involve exactly $j$ linear entries, and the other coefficients are fixed by the $a_i$. Thus $\overline w_j$ is a homogeneous polynomial of degree $j$ in the entries of $[u]A\bmod\varpi$; this remains true if some $a_i$ are equal.

Define $\cU_1$ by the nonvanishing of $\det(\overline w_0,\ldots,\overline w_h)$. It is scalar-invariant by homogeneity. It is nonempty: for the test matrix having diagonal entries $\varpi^{a_i}$ and superdiagonal entries $u$, and all other entries zero, deleting column $i$ gives determinant $\varpi^{s_{i-1}}u^{h-i+1}$. The normalized columns are, up to signs, the standard basis in reverse order. Thus the defining determinant is nonzero.

The polynomial column $d(A)$ can be written as
\[
 d(A)=(w_0,\ldots,w_{h-1},w_h+u w(u))
 \begin{pmatrix}\varpi^{s_h}\\\varpi^{s_{h-1}}u\\\vdots\\\varpi^{s_1}u^{h-1}\\u^h\end{pmatrix}
\]
for a column $w(u)\in D[u]^{h+1}$. The square matrix on the right has invertible reduction at $(\varpi,u)$ under the open condition. Multiplication by it and by its inverse expresses each set of coordinates as $\mathscr S$-linear combinations of the other. The entries of $d(A)$ therefore generate precisely the displayed monomial ideal. For $0\leq j\leq h$, we have $s_{h-j}\leq b-j$, since the omitted $j$ exponents are positive. Thus $\varpi^{b-j}u^j$ is in the ideal. For $h<j\leq b$ the same conclusion follows from divisibility by $u^h$. These monomials generate $(\varpi,u)^b$, proving \eqref{eq:minors}.

Laplace expansion gives $A d(A)=0$. Over the fraction field of $\mathscr S$ the kernel is one-dimensional since $I_h(A)\ne0$. The ring $\mathscr S$ is a UFD by Gauss's lemma and localization. As $I_h(A)$ contains powers of the relatively prime prime elements $\varpi$ and $u$, the entries of $d(A)$ have no common nonunit irreducible divisor. If a fraction $f/g$ in lowest terms satisfies $(f/g)d(A)\in\mathscr S^{h+1}$, every irreducible factor of $g$ must divide all entries of $d(A)$. Hence $g$ is a unit. This proves \eqref{eq:kerlift}.
\end{proof}

\begin{lemma}\label{lem:rankone}
Let $A_R$ be an $h\times(h+1)$ matrix over $R$ with the augmentation as \eqref{eq:augumentation-minors} in Lemma~\ref{lem:minors}. If $[u]A_R\bmod\varpi\in\cU_1$, then
\[
 \aug(\ker_R A_R)\subseteq\varpi^{\min(b,d_e(n))}De_{h+1}.
\]
\end{lemma}
\begin{proof}
Choose a polynomial lift $A(u)$ with the indicated constant term, which is possible because $q_n(0)=0$. Its linear coefficient modulo $\varpi$ is independent of the lift. Put $\mathfrak m=(\varpi,u)$ in $\mathscr S$ and $\nu_n=q_n/u$. We claim that the $\mathfrak m$-adic order of $\nu_n$ is $d_e(n)$. For $1\leq j\leq p^n$, write $s=v_p(j)$. The identity
\[
 j\binom{p^n}{j}=p^n\binom{p^n-1}{j-1}
\]
gives $v_p\binom{p^n}{j}=n-s$. Indeed, modulo $p$ the coefficients of $(1+X)^{p^n-1}=(1+X^{p^n})/(1+X)$ are alternately $1,-1$ through degree $p^n-1$. Thus the term $\binom{p^n}{j}u^{j-1}$ has order $e(n-s)+j-1$. Among the indices $j$ with valuation $s$ this is minimized at $j=p^s$. There is no cancellation between the terms of minimal order: their initial forms have distinct $u$-degrees in $\operatorname{gr}_{\mathfrak m}\mathscr S=k[\overline\varpi,\overline u]$. This proves the claim. In particular $\nu_n\in\mathfrak m^{d_e(n)}$.

For $x_R\in\ker A_R$ choose a lift $x\in\mathscr S^{h+1}$. By \eqref{eq:cycring} there is $y\in\mathscr S^h$ such that $Ax=u\nu_n y$. Set $c_0=\max(0,b-d_e(n))$. Then $\varpi^{c_0}\nu_n\in\mathfrak m^b\subseteq I_h(A)$. Every maximal minor $\Delta$ annihilates $\operatorname{coker}A$. Indeed, if $A_I$ is the corresponding square submatrix, $A_I\operatorname{adj}(A_I)y=\Delta y$, and padding $\operatorname{adj}(A_I)y$ by a zero coordinate places it in the source of $A$. Summing these identities gives the assertion for the whole ideal $I_h(A)$. It follows that there exists $w\in\mathscr S^{h+1}$ satisfying $Aw=\varpi^{c_0}\nu_n y$. Consequently $A(\varpi^{c_0}x-uw)=0$, so $\varpi^{c_0}x-uw\in\mathscr S d(A)$ by Lemma~\ref{lem:minors}. Evaluation at $u=0$ is defined on $\mathscr S$, since denominators outside $(\varpi,u)$ have unit constant term. At zero the cofactor column is $\pm\varpi^b e_{h+1}$. We obtain $\varpi^{c_0}x(0)\in\varpi^bDe_{h+1}$, and division in the DVR yields the claim since $b-c_0=\min(b,d_e(n))$.
\end{proof}

\begin{proof}[Proof of the upper bound inclusion \eqref{eq:upper}]
Let $A_R$ consist of the first $h+1$ columns of $B$. Define $\cU$ to be the inverse image of $\cU_1$ under the projection onto these columns. It is nonempty, Zariski-open, and invariant under scalar multiplication. For $z\in\bid{R}{r}J_B$, put
\[
 x=\iota_{e_{h+r}^*}\cdots\iota_{e_{h+2}^*}(z)\in P,
\]
where $e_i^*$ are the coordinate functionals; for $r=1$ the expression is $z$ itself. Anticommutation with every row contraction shows $Bx=0$. Contracting once more with any of the coordinate functionals already used gives zero, so the coordinates of $x$ numbered $h+2$ through $h+r$ vanish. Hence its first $h+1$ coordinates form an element of $\ker_R A_R$. If $\aug^{(r)}(z)=a\omega_0$, augmentation commutes with the contractions and gives $\aug(x)=\pm a e_{h+1}$. Lemma~\ref{lem:rankone} now shows that $a$ is divisible by $\varpi^{\min(b,d_e(n))}$. This is \eqref{eq:upper}. The same open set works for all $n$. Finally $(\varpi^b,p^n)D=\varpi^{\min(b,en)}D$, so the claimed exact cases follow. This completes the proof of Proposition~\ref{prop:algebra}.
\end{proof}

\begin{remark}[One elementary divisor]
The distinction between the bounds for large $e$ can be seen directly in the case $h=1$. Under the open condition of Lemma~\ref{lem:minors}, $I_1(A)=(\varpi^b,u)$. If $c=\max(0,b-en)$, then $\varpi^c\nu_n$ belongs to this ideal: its constant term is $\varpi^c p^n$ and its remaining terms are multiples of $u$. In the lifting argument of Lemma~\ref{lem:rankone} this is the only membership required. It gives the upper bound $\varpi^{\min(b,en)}D\omega_0$ after contraction, which agrees with \eqref{eq:lower} for every $e$. Thus when $Y$ is cyclic and has finite positive length, the exact index in Theorem~\ref{thm:corestr}\textup{(iv)} holds for every coefficient field. The primes are furnished by Proposition~\ref{prop:generic} applied to the same open set.
\end{remark}

\section{Cyclotomic Iwasawa cohomology and its minimal complexes}\label{sec:coh}


\subsection{Compact coefficients and residual duality}
Set $\TT=T\otimes_\OO\Lambda(\Psi^{-1})$ and
\[
 C=\RG(G_{\Q,S},\TT)\Lten_\Lambda D.
\]
For an admissible pair $(\ell, n)$, we set $G=G_{\ell,n}$ and $R=R_{\ell,n}$. Write $\Psi_{\ell,n}:G_{\Q,S_\ell}\to\Gamma\times G$ for the quotient map, and put
\[
 C_{\ell,n}=\RG(G_{\Q,S_\ell},T\otimes_\OO\Lambda[G](\Psi_{\ell,n}^{-1}))\Lten_\Lambda D.
\]
We use continuous cohomology, Tate cohomology at the real place for local and compactly supported complexes, and the compact-coefficient perfection and derived base-change theorem (as in \cite[Proposition 1.6.5(2)--(3)]{FK}, also used in \cite[Section 3.1]{FW}). \footnote{For clarity, the inputs to this standard theorem are that the coefficient rings $\Lambda$ and $\Lambda[G]$ are complete noetherian local rings of finite residue characteristic, that the coefficient representations are finite free over them, and that the relevant global and finite local Galois groups have finite $p$-cohomological dimension and finite cohomology with finite $p$-primary coefficients. These conditions hold for $G_{\Q,S}$ and $G_{\Q,S_\ell}$ (with $p\in S$, $p$ odd), and for the local groups.} Real Tate complexes are acyclic because 2 is invertible. Thus the cohomology complexes in question are perfect and commute with derived coefficient base change.

We spell out the passage from these complexes to the inverse limits. For a finite abelian quotient $\Delta$ cutting out $E/\Q$, the module $T\otimes_\OO\OO[\Delta]$ with inverse diagonal twist is induced from $T|_{G_E}$. One identifies the permutation basis of cosets with the group basis by inversion. Projection of group rings for $E'/E$ then sums the coefficients over each fibre. Under Shapiro this is transfer on cohomology. The cochain modules form an inverse system with surjective transition maps: an $\OO$-linear section of each projection of the free coefficient modules is continuous and gives a section on continuous cochains. Cochains with inverse-limit coefficients are the inverse limit of these complexes by the universal property of the inverse-limit topology.

For a countable tower $(B_j,f_j)$ of compact Hausdorff abelian groups one has $\varprojlim{}^1 B_j=0$. Given $(b_j)$, the equations $a_j-f_j(a_{j+1})=b_j$ in $\prod_j B_j$ cut out closed sets. Every finite collection has a solution by backward substitution. Compactness gives a simultaneous solution, which is exactly surjectivity of the difference map computing $\varprojlim{}^1$. The finite-layer cohomology groups with lattice coefficients are compact, as follows by passage to the finite quotients $T/\varpi^a T$ and finiteness of their cohomology. The inverse-limit cohomology sequence therefore identifies the cohomology of the compact complexes with the corestriction limits. Flat localization now gives $H^1(C)=H$, $H^2(C)=Y$, and $H^1(C_{\ell,n})=H_{\ell,n}$.

Put $A=\F[[t]]$, and let $\overline\Psi$ denote the tautological character with values in $A^\times$. Define the $A$-lattices and their $k$-representations
\[
 M_A=\overline T\otimes_\F A(\overline\Psi^{-1}),\quad M'_A=\Hom_A(M_A,A)(1),\qquad M=M_A[1/t],\quad M'=M'_A[1/t].
\]
The Tate twist uses the mod-$p$ cyclotomic character $\overline\chi:G_{\Q,S}\to\F_p^\times$. In particular
\[
 M'=\overline T^\vee(1)\otimes_\F k(\overline\Psi),\qquad \langle\ ,\ \rangle:M\times M'\to k(1)
\]
is a perfect equivariant $k$-bilinear pairing. Here $\overline T^\vee=\Hom_\F(\overline T,\F)$, with the contragredient action, and $k(1)$ denotes $k\otimes_{\F_p}\mu_p$. We equip $k$ and these finite-dimensional spaces with their $t$-adic topology. For any profinite group $J$, a continuous cochain $J^i\to M$ has compact image, contained in $t^{-N}M_A$ for some integer $N$. Conversely, any such cochain is continuous as a map to $M$. Therefore the continuous cochains with coefficients in $M$ are the localization of those with coefficients in $M_A$, and similarly for $M'$. In particular
\begin{equation}\label{eq:resbase}
 C\Lten_D k\simeq\RG(G_{\Q,S},M).
\end{equation}

Local Tate duality and global Poitou--Tate duality in this setting give
\begin{equation}\label{eq:pt}
 \RG(G_{\Q,S},M)\simeq\RHom_k(\RG_c(G_{\Q,S},M'),k)[-3]
\end{equation}
and the analogous local duality with shift $[-2]$. Here the compactly supported complex is the shifted mapping cone of the localization map, with the conventions of \cite[Sections 5.3--5.4]{Ne}. For the coefficient extension, cup product with evaluation takes values in $A(1)$. The compact-support trace in degree three and the local invariant in degree two are obtained coefficientwise, using $A=\prod_{i\geq0}\F t^i$ and the usual invariant for $\F_p(1)$ extended $\F$-linearly. Equivalently, compose the cup product with truncation in the top degree and the trace there. This defines morphisms of perfect $A$-complexes, compatible with reduction modulo $t$. On the closed fibre, composition with $\operatorname{Tr}_{\F/\F_p}$ identifies the $\F$-linear dual pairing with classical finite-coefficient duality. Nondegeneracy of the field trace gives an isomorphism on that fibre. A bounded free representative for the cone can be made minimal by cancelling unit entries. Its reduction has zero differential and is acyclic, so every term is zero. Hence the morphism is an isomorphism over $A$. Localizing at $t$ gives \eqref{eq:pt} and the local analogue. This argument also identifies the induced cohomology pairing with the cup product and sum of local invariants used below \cite[\S\S5.1--5.4]{Ne}.

\begin{lemma}[Local acyclicity]\label{lem:local}
For any finite prime $v\ne p$, the local cohomology complexes for $M$ and $M'$ are acyclic. At $p$, they have zero cohomology in degrees zero and two. The localized perfect complexes attached to $T\otimes_\OO\Lambda(\Psi^{-1})$ and $T^\dagger\otimes_\OO\Lambda(\Psi)$ have the same vanishings. The global invariant spaces of $M$ and $M'$ are zero.
\end{lemma}
\begin{proof}
For any rational prime $v\ne p$, its pro-$p$ component $[v]$ in $\Gamma$ is nontrivial, since otherwise the positive integer $v>1$ would be a root of unity in $\Z_p^\times$. Write $[v]=\gamma^a$ with $0\ne a\in\Z_p$. Its image $(1+t)^a$ in $A^\times$ has infinite order. Indeed, if $a=p^s a_0$ with $a_0\in\Z_p^\times$, then its first nonconstant term is of degree $p^s$, with coefficient $a_0\bmod p$; the same reasoning for any nonzero multiple of $a$ proves the assertion. This argument also shows that $\Gamma\to A^\times$ is injective.

Choose a positive power of a local Frobenius lift that acts trivially on the finite residual representations $\overline T$ and $\overline T^\vee(1)$. On $M$ and $M'$ that power acts by the inverse and the direct powers of $[v]$, respectively, so it has no invariant vector. Consequently both local invariant spaces vanish. Local duality gives vanishing of degree-two cohomology, and the local Euler characteristic gives vanishing of degree one. To apply the latter over $k$, take a finite free representative for $M_A$-cohomology. Its alternating rank is unchanged by reduction at $t$ and by extension to $k$. The finite-coefficient local formula gives alternating rank zero at $v\ne p$ and $-d$ at $p$ over $\Q$. This also applies to the dual lattice. At $p$, the image of inertia in $\Gamma$ is infinite (indeed the cyclotomic extension is totally ramified). The intersection of inertia with the kernels of the finite residual representations still has infinite image in $\Gamma$. Choose an element there with nontrivial image in $\Gamma$ and repeat the invariant and dual-invariant arguments. Global invariant spaces are contained in the local invariant spaces at $p$.

For the assertions over $D$, take minimal bounded free representatives of the localized perfect complexes. Their differentials reduce to zero modulo $\varpi$, so the ranks of their terms are the dimensions of the derived residual cohomology groups. If these groups vanish in a degree then the corresponding term is zero. This proves the claimed localized vanishings. The minimal-complex assertion used here follows by successively cancelling a pair of free summands on which a differential has a unit entry, as explained in more detail below.
\end{proof}

\subsection{Change of support and minimal matrices}
\begin{lemma}\label{lem:basechange}
For every admissible pair $(\ell, n)$, there is a canonical isomorphism
\begin{equation}\label{eq:basechange}
 C_{\ell,n}\Lten_R D\simeq C
\end{equation}
where $R\to D$ is augmentation. Under this isomorphism the morphism on degree-one cohomology induced by augmentation is corestriction, followed by the inverse of change of support.
\end{lemma}
\begin{proof}
Derived base change over $\Lambda[G]$ identifies the left side with the localized complex
\[
 \RG(G_{\Q,S_\ell},\TT)\otimes_\Lambda D.
\]
The localization triangle for adding the unramified prime $\ell$ to $S$ has residue term
\[
 \RG(\F_\ell,\TT(-1))[-1].
\]
To see the twist and shift, compare the unramified local complex at $\ell$ with the full one in the change-of-support triangle. The lattice $\TT$ is unramified there. The positive-degree inertia cohomology is concentrated in degree one, where continuous homomorphisms from the maximal tame pro-$p$ quotient $\Z_p(1)$ identify it with $\TT(-1)$. Applying residue-field cohomology gives the displayed cone. Before the shift it is the two-term complex with differential arithmetic Frobenius minus one. After localization it is acyclic. On its derived closed fibre a positive Frobenius power killing the finite residual representation and the residual Tate twist acts by a nontrivial scalar, as in Lemma~\ref{lem:local}. Thus Frobenius minus one is invertible over $k$, and the localized perfect residue complex is acyclic. Inflation from support $S$ to $S_\ell$ is therefore an isomorphism after localization. Under Shapiro at finite levels the augmentation of an induced module is summation over cosets and the induced map in cohomology is corestriction. These maps commute with the inverse-limit transition maps. For instance, on degree-zero invariants of a trivial coefficient module, augmentation of the invariant group sum multiplies by $p^n$, in agreement with transfer. This gives the asserted identification.
\end{proof}

\begin{lemma}\label{lem:minimal}
The complex $C$ admits a minimal free model in degrees one and two. Its first cohomology $H$ is free and its second cohomology $Y$ is finitely generated over $D$. If
\begin{equation}\label{eq:smithY}
 Y\simeq D^q\oplus\bigoplus_{i=1}^{h}D/\varpi^{a_i}D,\qquad 1\leq a_1\leq\cdots\leq a_h,
\end{equation}
then $H$ has rank $r+q$ and one can choose a model
\begin{equation}\label{eq:smithB}
 C\simeq[D^{h+q+r}\xrightarrow{B_0}D^{h+q}],\quad
 B_0=\begin{pmatrix}\operatorname{diag}(\varpi^{a_1},\ldots,\varpi^{a_h})&0\\0&0\end{pmatrix}.
\end{equation}
The last $q$ rows and the last $q+r$ columns of $B_0$ are zero. For every admissible pair there is a minimal model $[R^{h+q+r}\xrightarrow{B_{\ell,n}}R^{h+q}]$ of $C_{\ell,n}$ whose augmentation is the fixed model \eqref{eq:smithB} under \eqref{eq:basechange}.
\end{lemma}
\begin{proof}
The complex on the right of \eqref{eq:resbase} is concentrated in cohomological degrees one and two by the global $p$-cohomological dimension and Lemma~\ref{lem:local}. Over a local ring a perfect complex has a bounded free representative. If a differential in such a representative has a unit entry, elementary row and column operations put that entry in a diagonal $1$-block with all other entries in its row and column zero. The complex identities ensure that the adjacent differentials vanish on the corresponding block. Removing the contractible $[B\xrightarrow{1}B]$ summand reduces the total number of free generators by two. Repetition terminates, giving a minimal representative all of whose differentials have entries in the maximal ideal. In its derived closed fibre every differential is zero, so the ranks of its terms are exactly the dimensions of the closed-fibre cohomology groups. Applied to $C$, this proves the two-term assertion. The kernel of its differential is a finite free $D$-module, and its cokernel is finite over $D$.

The global Euler characteristic formula on finite $p$-primary coefficients over $\F$ gives the difference of the degree-one and degree-two dimensions as $r$ (in general $-\chi(G_{\Q,S},\overline T)=\dim_\F\overline T^{c=-1}$). The Euler characteristic of the perfect $A$-complex is unchanged by reduction to $\F$ and by extension to $k$. Thus $\dim_kH^1(G_{\Q,S},M)-\dim_kH^2(G_{\Q,S},M)=r$. The same difference of ranks holds for the terms of $C$. Over $D$ this gives $\rank H-\rank Y=r$, hence $\rank H=r+q$. Smith normal form over $D$ gives \eqref{eq:smithY} and \eqref{eq:smithB}, with positive exponents because the model is minimal.

By \eqref{eq:basechange}, the derived closed fibre of $C_{\ell,n}$ over the local ring $R$ is the same as that of $C$ over $D$. The cancellation argument gives a two-term minimal model over $R$ of the indicated sizes. Its augmentation is minimal over $D$, since $(\varpi,u)$ maps into $(\varpi)$. The isomorphism \eqref{eq:basechange} is represented on these free complexes by a chain homotopy equivalence. After reduction to $k$, both differentials are zero, so the chain map is an isomorphism in each degree. Nakayama's lemma gives an isomorphism in each degree over $D$. The matrices of these base changes lift to invertible matrices over $R$ by the constant inclusion $D\hookrightarrow R$. Choosing bases accordingly proves the final assertion. In particular all these models have reductions compatible with the same fixed bases over $k$.
\end{proof}

\subsection{Determinant corestriction and dual residual spaces}
Apply Lemma~\ref{lem:cycles} to the two-term model over $R$ in Lemma~\ref{lem:minimal}. The augmentation map \eqref{eq:augj} is the desired integral map \eqref{eq:corj}. To check independence of the chosen model, tensor with $K$. Augmentation $K[G]\to K$ is flat, since the source is a product of fields. The cohomological map is the canonical corestriction of Lemma~\ref{lem:basechange}; its $j$-th exterior power on the trivial-character factor is the rationalization of \eqref{eq:augj}. The target $\bigwedge_D^jH$ is torsion-free, so at most one integral map can have that rationalization. This proves canonicity, including independence of the Smith bases. More explicitly, on a decomposable rational wedge $x_1\wedge_{K[G]}\cdots\wedge_{K[G]}x_j$ its value is
\[
  \cor(x_1)\wedge_K\cdots\wedge_K\cor(x_j).
\]
Here ordinary transfer satisfies $\cor(a x)=\aug(a)\cor(x)$ for $a\in K[G]$. Hence this formula is balanced over $K[G]$ with target scalar action by augmentation. It characterizes the map by multilinearity. Lemma~\ref{lem:cycles} is what ensures integrality on the potentially larger lattice of alternating functionals. Exterior biduals before and after localization agree because localization commutes with exterior powers and with Hom of finitely presented modules.

Define
\[
 U=H^1(G_{\Q,S},M),\qquad W=\ker\left(H^1(G_{\Q,S},M')\to\bigoplus_{v\in S}H^1(\Q_v,M')\right).
\]
The long exact sequence of the compact support cone and the vanishing of all local $H^0$ of $M'$ (with the Tate convention at infinity) identify $W=H^1_c(G_{\Q,S},M')$. By \eqref{eq:pt}, $H^2(G_{\Q,S},M)=W^*$ via the cup product and trace. In particular, if $a=\dim_k U$ and $b'=\dim_k W$, then $a=h+q+r$ and $b'=h+q$. Fix cocycles $x_1,\ldots,x_a$ representing the basis of $U$ coming from \eqref{eq:smithB}, and cocycles $y_1,\ldots,y_{b'}$ representing the basis of $W$ dual to the degree-two basis. The choices are fixed as the auxiliary prime varies. Change of support at $\ell\notin S$ gives the same residual cohomology and the same compact-support duality identification, since the local complexes for both modules are acyclic there; the trace is compatible with this comparison by the sum-of-local-invariants convention. Concretely a compactly supported class represented at support $S$ by $y$ and local primitives extends to $S_\ell$ by the unique primitive of $y$ at $\ell$. Existence and uniqueness follow from $H^1(\Q_\ell,M')=H^0(\Q_\ell,M')=0$. Thus the pairing at the enlarged support uses the same fixed bases as at $S$.

\section{Generic first-order Bockstein maps}\label{sec:bockstein}

We prove the arithmetic statement needed for both the free and torsion parts of $Y$. We continue to allow $q\geq0$. The substantive representation-theoretic assumption from now on is that $\overline T$ is absolutely irreducible over $\F$.

\begin{proposition}[Genericity at one auxiliary prime]\label{prop:generic}
Let $\cO$ be a nonempty Zariski-open subset of $\Mat_{b',a}(k)$ invariant under multiplication by $k^\times$. For every $m\geq1$, infinitely many primes $\ell\notin S$ with $\ell\equiv1\pmod{p^m}$ have the following property: with compatible choices of cyclic generators for $G_{\ell,n}$, the first-order matrix $[u]B_{\ell,n}\bmod\varpi$ belongs to $\cO$ simultaneously for $1\leq n\leq m$.
\end{proposition}

To prove the proposition, it suffices to treat $a,b'>0$, since in the other cases the matrix space is a point and Dirichlet's theorem supplies the primes. We first identify the matrix with a connecting homomorphism, then compute its entries as local invariants. The last two subsections show that the Frobenius values in that computation meet the prescribed open set.

\subsection{The Bockstein as a cup product}
For $\ell\equiv1\pmod p$, let $\lambda_\ell:G_{\Q,S_\ell}\to\F_p$ be a nonzero character of the cyclic degree-$p$ quotient attached to $\Q(\mu_\ell)$. For a chosen generator $\delta$ of $G_{\ell,n}$ it is defined by sending $g$ to the exponent of $\delta$ in its image modulo $p$. Compatible cyclic generators at successive depths induce the same character. Because $F_{\ell,1}$ is totally ramified at $\ell$, $\lambda_\ell$ is nontrivial on inertia at $\ell$. Define
\[
 \mathcal B_\ell:U\to W^*,\qquad x\mapsto [\lambda_\ell\cup x],
\]
using the preceding change-of-support and duality identifications. Cup products are the continuous inhomogeneous ones with the indicated actions.

\begin{lemma}\label{lem:bockstein}
In the fixed bases of $U$ and $W^*$ one has $[u]B_{\ell,n}\bmod\varpi=-\mathcal B_\ell$.
\end{lemma}
\begin{proof}
There is a compact coefficient specialization $\Lambda[G_{\ell,n}]\to A[\epsilon]/(\epsilon^2)$ given by reduction modulo $\varpi$ and $\delta\mapsto1+\epsilon$; it respects the cyclic relation since $(1+\epsilon)^{p^n}=1$. After inverting $t$ this induces $R\to k[\epsilon]/(\epsilon^2)$ and takes the cohomology complex to that of the deformation of $M$ by $1-\epsilon\lambda_\ell$. Its coefficient sequence has submodule $\epsilon M\simeq M$ and quotient $M$. On a lift of a degree-one cocycle $x$ the inhomogeneous differential changes by $-\epsilon\lambda_\ell(g)g x(g')$ on $(g,g')$, exactly the negative cup product. Thus the connecting map on cohomology is $-\mathcal B_\ell$. On the specialized minimal model the differential is $\epsilon([u]B_{\ell,n}\bmod\varpi)$ because $B_0\bmod\varpi=0$. Its connecting map is the linear coefficient of the matrix. Naturality of the connecting map identifies these two computations. In particular a change of minimal model inducing the fixed residual bases cannot affect the result. More explicitly, changes of basis congruent to the identity at the closed point contribute to the linear coefficient only through terms involving $B_0\bmod\varpi=0$. Replacing the cyclic generator multiplies the logarithm by a common element of $\F_p^\times$.
\end{proof}

\subsection{Scalar cochains and Frobenius evaluation}\label{sec:scalar}
Use additive notation for $k(1)$ and identify it with $k$ as a vector space by choosing a nonzero basis vector of $\mu_p\otimes_{\F_p}k$. For any pair $x\in\{x_i\}$, $y\in\{y_j\}$, the contracted cup product is the two-cocycle
\[
 (x\cup y)(g,g')=\langle x(g),g y(g')\rangle.
\]
At a finite $v\in S$ choose $D_v$ with $\partial D_v=y|_v$. The identity $\partial(x|_v\cup D_v)=-x|_v\cup y|_v$ shows that the localized two-cocycle is exact. The same vanishing at the real place follows from $p$ odd. The localization map in degree two for $\F_p(1)$ is injective: by Poitou--Tate duality its kernel is dual to the kernel of localization on $H^1(G_{\Q,S},\F_p)$, the characters trivial at all old decomposition groups. Such characters are everywhere unramified over $\Q$ (also at the real place since $p$ is odd), and the class group of $\Q$ is trivial, so they vanish. For $A(1)$ the continuous cochain complex is, coefficientwise, a product of copies of that for $\mu_p$ after choosing an $\F_p$-basis of $\F$; products of vector-space complexes preserve cohomology. The same holds for localization, since $S$ is finite. Inversion of $t$ preserves injectivity and gives the result for $k(1)$. Therefore we can choose a continuous degree-one cochain $b_{xy}:G_{\Q,S}\to k(1)$ such that
\begin{equation}\label{eq:primitive}
 \partial b_{xy}=x\cup y.
\end{equation}
Choose one primitive for each pair of representatives and extend bilinearly on their spans. If two choices differ by a scalar cocycle $a$, then for a prime with $\lambda_\ell$ trivial at the old places the trace of $\lambda_\ell\cup a$ at $\ell$ is zero by global reciprocity: both factors are unramified outside $S_\ell$, and all the other local cup products vanish. Thus the local functional computed below is independent of the primitive. This use of the vanishing of the scalar localization kernel is where the arithmetic of $\Q$ enters.

For any $g\in G_{\Q,S}$ for which $M'(g)-1$ is invertible, put
\begin{equation}\label{eq:Z}
 D_y(g)=(M'(g)-1)^{-1}y(g),\qquad Z_g(x,y)=b_{xy}(g)+\langle x(g),gD_y(g)\rangle.
\end{equation}
Let $Z_g$ be the matrix with $(j,i)$ entry $Z_g(x_i,y_j)$ after the fixed scalar identification. The expression is continuous on the open locus of invertibility for the $t$-adic topology.

\begin{lemma}\label{lem:eval}
Suppose that $\lambda_\ell|_{G_{\Q_v}}=0$ for every $v\in S$. For any arithmetic Frobenius representative $g$ at $\ell\notin S$ in $G_{\Q,S}$ such that $M'(g)-1$ is invertible, there is a scalar $c_\ell\in k^\times$, independent of $x,y$, with
\[
 \mathcal B_\ell(x)(y)=c_\ell Z_g(x,y).
\]
\end{lemma}
\begin{proof}
For each finite $v\in S$, choose $D_v\in M'$ with $y|_{G_{\Q_v}}=\partial D_v$, using the definition of $W$. At $\ell$, the action and $y$ are unramified because they come from $G_{\Q,S}$. The value of $y$ on Frobenius determines its restriction as an unramified cocycle, since the powers of Frobenius are dense in the procyclic quotient and the cocycle is continuous. By invertibility we may take $D_\ell=D_y(g)$. Indeed $(g-1)D_\ell=y(g)$ and both sides of the claimed cocycle identity agree on inertia and Frobenius. The tuple $(y,(D_v))$ is a degree-one cocycle of the compact support cone. The finite local primitives are unique since the local invariants vanish. The Tate complex at the real place can be replaced by zero.

We use the cone convention with degree-$i$ terms $(a,(c_v))$ where $a$ is of degree $i$ and $c_v$ of degree $i-1$, and differential $(a,(c_v))\mapsto(\partial a,(a|_v-\partial c_v))$. The trace on a class supported in a single finite local component is its local invariant up to the single sign fixed by this cone convention; cf.\ \cite[Lemma 4.2]{FW}. For a degree-$s$ ordinary cochain $f$ its product with a compactly supported cochain $(a,(c_v))$ has global part $f\cup a$ and local parts $(-1)^s f|_v\cup c_v$; the sign follows by checking the Leibniz rule against this differential. Thus the product of $\lambda_\ell\cup x$ (degree two) with the compactly supported lift of $y$ is represented by
\[
 (\lambda_\ell\cup x\cup y,((\lambda_\ell\cup x)|_v\cup D_v)_v).
\]
The cochain $-\lambda_\ell\cup b_{xy}$ has differential $\lambda_\ell\cup x\cup y$, by \eqref{eq:primitive} and the degree-one cup-product sign. Subtract the cone boundary of $(-\lambda_\ell\cup b_{xy},0)$. The global component is zero; the old local components are zero since $\lambda_\ell$ vanishes there. The sole remaining component, in degree two at $\ell$, is
\[
 \lambda_\ell\cup(b_{xy}+x\cup D_\ell)|_{G_{\Q_\ell}}.
\]
The second factor is a cocycle: $\partial(x\cup D_\ell)=-x\cup\partial D_\ell=-x\cup y$. It is unramified, because all its ingredients except $\lambda_\ell$ come from the unramified quotient. Its Frobenius value is exactly \eqref{eq:Z}, since $(x\cup D_\ell)(g)=\langle x(g),gD_\ell\rangle$.

The compact-support trace of a class with zero global component and a single local component is, up to the fixed cone sign, its local invariant. Since $\ell\equiv1\pmod p$, $k(1)$ has trivial local action at $\ell$ and the unramified line in $H^1(\Q_\ell,k(1))$ is identified with $k(1)$ by Frobenius evaluation. The pairing with $\lambda_\ell$ on that line is nonzero. Indeed, with finite $\F_p$ coefficients the unramified lines in $H^1(\Q_\ell,\F_p)$ and $H^1(\Q_\ell,\mu_p)$ are both one-dimensional, the full spaces are two-dimensional by the local Euler characteristic and duality, and the unramified lines pair to zero since the residue-field Galois group has $p$-cohomological dimension one. Perfectness identifies the annihilator of either unramified line with the other one. The character $\lambda_\ell$ is ramified and therefore not in this annihilator. Extending coefficients to $k$ preserves the nonzero functional. The trace is consequently a common nonzero scalar times the Frobenius value, proving the lemma. The proof uses invertibility over $k$ only; it does not require invertibility over $A$ or of the untwisted residual Frobenius.
\end{proof}

\subsection{Simultaneous cocycle density}\label{sec:density}
Write $\overline\rho$ for the action on $\overline T$, and set
\[
 J=\ker(\overline\rho,\overline\chi,\Psi)\subseteq G_{\Q,S}.
\]
The subgroup $J$ acts trivially on $M,M',k(1)$. The restriction of each chosen cocycle to $J$ is an additive homomorphism. Set
\[
 \cA=M^a\oplus(M')^{b'},\qquad
 \mathcal W=\{((x_i(v))_{i=1}^a,(y_j(v))_{j=1}^{b'}):v\in J\}\subseteq\cA.
\]
\begin{lemma}\label{lem:density}
The subset $\mathcal W$ is Zariski dense in the affine $k$-space $\cA$.
\end{lemma}
\begin{proof}
The image of $\ker(\overline\rho,\overline\chi)$ in $\Gamma$ is open, since this subgroup has finite index in $G_{\Q,S}$. Hence the quotient $G_{\Q,S}/J$, viewed inside $\im(\overline\rho,\overline\chi)\times\Gamma$, contains a central element $s$ with coordinates $(1,1,\gamma^{p^A})$ for some integer $A\geq0$. Put $z_s=(1+t)^{p^A}$. It acts on $M$ by $z_s^{-1}$ and on $M'$ by $z_s$. These scalars are distinct since $z_s^2\ne1$, and both differ from one by Lemma~\ref{lem:local}. Absolute irreducibility of $\overline T$ implies absolute simplicity of $M$ and $M'$ over $k$: twisting by a character does not change invariant subspaces, and the finite residual representation and its dual remain irreducible after scalar extension. The different central scalars imply that the two modules are nonisomorphic. In particular their equivariant endomorphism rings are both $k$.

For either module $N=M,M'$ restriction $H^1(G_{\Q,S},N)\to H^1(J,N)$ is injective. To see this, note that $J$ acts trivially, so a cocycle whose restriction class is zero vanishes on $J$ as a cochain, and descends to the quotient. If $f$ denotes the descended cocycle, centrality of $s$ gives
\[
 f(s)+s f(g)=f(g)+g f(s),\qquad (s-1)f(g)=(g-1)f(s).
\]
Since $s-1$ is invertible on $N$, $f(g)=(g-1)(s-1)^{-1}f(s)$ is a coboundary.

The $k$-span of $\mathcal W$ is a subrepresentation of $\cA$. Indeed, for any lift $\tau\in G_{\Q,S}$ and $v\in J$, the cocycle identity and trivial action of $v$ give $x_i(\tau v\tau^{-1})=\tau x_i(v)$, and the same holds for the $y_j$. If the span were proper, semisimplicity of the direct sum of the two simple modules would give a nonzero equivariant map $\cA\to M$ or $\cA\to M'$ annihilating the span. Schur's lemma and nonisomorphism show that such a map is a nonzero $k$-linear combination of coordinate projections within the corresponding isotypic summand. Consequently a nonzero linear combination of the chosen basis cocycles would vanish on $J$. By the injectivity just proved, its cohomology class would be zero, contradicting linear independence of the chosen classes (for $y_j$, in the subspace $W$). This proves that $\mathcal W$ spans $\cA$. Semisimplicity here concerns only the specified direct sum of simple modules. Every quotient of this direct sum is semisimple, including in residue characteristic dividing the order of the finite residual image.

To upgrade spanning to density, observe that $\mathcal W$ is additive and stable under $s,s^{-1}$ by the conjugation identity. The sum of the two endomorphisms acts on both summands by the same scalar $z_s+z_s^{-1}$. Hence $\mathcal W$ is stable under multiplication by every element of the subring $B_s=\F_p[z_s+z_s^{-1}]\subset k$. This is an infinite subring: in characteristic $p$,
\[
 z_s+z_s^{-1}-2=\frac{t^{2p^A}}{1+t^{p^A}},
\]
which has positive $t$-adic valuation, and its powers have distinct valuations. Choose a $k$-basis of $\cA$ contained in $\mathcal W$, using the spanning result. Additivity and $B_s$-stability imply that all tuples with coordinates in $B_s$ in this basis belong to $\mathcal W$. A polynomial over $k$ vanishing on such a grid is zero: in one variable it has infinitely many roots, and induction in the number of variables, regarding it as a polynomial in the last variable, proves the general statement. This gives the required density.
\end{proof}

\subsection{Commutators, choice of initial element and Chebotarev}
Let $g\in G_{\Q,S}$ be any element for which $M'(g)-1$ is invertible. For $v,w\in J$, write $[v,w]=vwv^{-1}w^{-1}$. The inhomogeneous differential convention is $\partial b(v,w)=v b(w)-b(vw)+b(v)$, so \eqref{eq:primitive} on $J$ gives
\[
 b_{xy}(vw)=b_{xy}(v)+b_{xy}(w)-\langle x(v),y(w)\rangle.
\]
Since $x,y$ restrict to homomorphisms on $J$, both vanish on $[v,w]$. Comparing $vw$ with $[v,w]wv$ in the preceding formula yields
\[
 b_{xy}([v,w])=-\langle x(v),y(w)\rangle+\langle x(w),y(v)\rangle.
\]
The commutator acts trivially on all coefficient modules, and \eqref{eq:primitive} gives $b_{xy}([v,w]g)=b_{xy}([v,w])+b_{xy}(g)$. Also $x([v,w]g)=x(g)$ and $y([v,w]g)=y(g)$; the actions on the modules do not change. Therefore
\begin{equation}\label{eq:comm}
 Z_{[v,w]g}(x,y)-Z_g(x,y)=-\langle x(v),y(w)\rangle+\langle x(w),y(v)\rangle.
\end{equation}
For a product of such commutators the differences add, since the same identities apply successively.

The right side of \eqref{eq:comm}, on all the fixed pairs, defines a bilinear map $\Phi:\cA\times\cA\to\Mat_{b',a}(k)$. Given a matrix unit with row $j$ and column $i$, take the first tuple supported on the $i$-th $M$ coordinate and the second on the $j$-th $M'$ coordinate. The perfect scalar pairing allows the $(j,i)$ entry to be any specified scalar and all other entries are zero. Consequently the sum of $ab'$ copies of $\Phi$ is a polynomial map onto the whole matrix space on $k$-points. By Lemma~\ref{lem:density}, the product of the corresponding copies of $\mathcal W$ is Zariski dense (use the same infinite grid argument). For any nonempty Zariski-open $\cO$, the inverse image of $\cO-Z_g$ under the sum map is nonempty and open, since the map is surjective and $k$ is infinite. It meets that dense set. Thus some product $c_J$ of $ab'$ commutators of elements of $J$ satisfies $Z_{c_Jg}\in\cO$.

We now choose $g$ with the correct local splitting conditions and without any assumption of a fixed-point-free element in the finite residual image. Fix $m\geq1$, and let $K_m$ be the compositum of the field cut out by $\overline T$, the field $\Q(\mu_{p^m})$, and the fields generated by $q^{1/p}$ for all finite primes $q\in S$. This is finite Galois over $\Q$: it contains $\mu_p$, hence all roots of each $X^p-q$, as well as the other indicated Galois extensions. It lies in the extension defining $G_{\Q,S}$, because the splitting fields of $X^p-q$ are unramified away from $p$ and $q$. The image of $G_{K_m}$ in $\Gamma$ is open and contains a nontrivial element. Choose $g$ in this subgroup of $G_{\Q,S}$ with $\Psi(g)\ne1$. It acts trivially on $\overline T$ and on $\mu_p$. Therefore the actions on $M$ and $M'$ are respectively the scalars $\overline\Psi(g)^{-1}$ and $\overline\Psi(g)$. In particular $M'(g)-1$ is invertible over $k$. For example, writing $\Psi(g)=\gamma^{p^s a}$ with $a\in\Z_p^\times$, the scalar $\overline\Psi(g)-1$ has $t$-adic valuation $p^s$. Its inverse exists in $k$, which is precisely the coefficient field used in \eqref{eq:Z}. The finite congruence modulo $p^m$ is compatible with this choice since $K_m\cap\Q_\infty$ is finite. This supplies the initial element for the commutator argument in arbitrary dimension; compare the dimension-two construction in \cite[Proposition 4.4]{FW}.

Every commutator of elements of $J$ fixes $K_m$. Indeed, $J$ fixes the residual representation and all $p$-power roots of unity: the latter follows because the cyclotomic character has finite part $\overline\chi$ and pro-$p$ part $\Psi$. Over $\Q(\mu_p)$ the action on the radicals $q^{1/p}$ factors through a subgroup of a product of copies of $\mu_p$, by the map taking the ratio of a conjugate of each radical to itself. This is abelian, so the commutators fix the radicals. Hence $g_1=c_Jg$ still fixes $K_m$ and acts on $M'$ as $g$ does. Choose the commutators as above to obtain $Z_{g_1}\in\cO$.

All cochains in \eqref{eq:Z} are continuous in the $t$-adic topology. Invertibility of $M'(g_1)-1$ and the condition $Z_{g_1}\in\cO$ are open for that topology: any defining nonzero polynomial condition near this point is continuous, and inversion of an invertible matrix is continuous. There is therefore an open normal subgroup $N_0$ of $G_{\Q,S}$, contained in the subgroup fixing $K_m$, such that the entire coset $g_1N_0$ satisfies both conditions. This uses the basis of open normal subgroups of a profinite group. Chebotarev's theorem applied to $G_{\Q,S}/N_0$ gives infinitely many primes $\ell\notin S$ whose arithmetic Frobenius class is the conjugacy class of the image of $g_1$. For each such prime one may choose a place above it, hence a Frobenius representative in $G_{\Q,S}$ lying in the prescribed coset. The matrices computed by the evaluation formula with this representative are the intrinsic Bockstein matrices, up to the common nonzero scalar.

These primes split completely in $K_m$, so $\ell\equiv1\pmod{p^m}$ and each finite $q\in S$ is a $p$-th power modulo $\ell$. The latter follows by reducing a chosen integral root of $X^p-q$ in a residue field equal to $\F_\ell$. The auxiliary character $\lambda_\ell$ of order $p$ factors through $(\Z/\ell\Z)^\times$ modulo its subgroup of $p$-th powers. It is unramified at each $q\in S$, $q$ finite, and its Frobenius value there is zero, so its restriction to that decomposition group is zero. At infinity it is zero since $p$ is odd. Lemma~\ref{lem:eval} now gives $\mathcal B_\ell\in\cO$ by scalar invariance. For $1\leq n\leq m$ choose the cyclic generators compatibly under restriction from $G_{\ell,m}$; the induced logarithms modulo $p$ all coincide. Lemma~\ref{lem:bockstein} gives $[u]B_{\ell,n}\bmod\varpi=-\mathcal B_\ell\in\cO$ at every depth. This completes the proof of Proposition~\ref{prop:generic}.

\section{Proof of the main theorems}\label{sec:mainproof}

\subsection{Euler factors are units}
\begin{lemma}\label{lem:unit}
If $\ell\ne p$ and $P(X)\in\OO[X]$ has at least one coefficient in $\OO^\times$, then both $P([\ell])$ and $P([\ell]^{-1})$ belong to $D^\times$. The same conclusion holds for a Laurent polynomial with nonzero reduction modulo $\varpi$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:local}, the reduction of $[\ell]$ has infinite multiplicative order in $k$. An element of $k$ algebraic over the finite field $\F$ lies in a finite field and, if nonzero, has finite multiplicative order. Thus the reduction of $[\ell]$ and its inverse are transcendental over $\F$. A nonzero polynomial over $\F$ cannot vanish at them. Reducing the evaluations modulo $\varpi$ now proves the claim, including the Laurent-polynomial version by multiplication by a power of the invertible argument. In particular the usual Euler polynomial with constant term 1 always satisfies this criterion.
\end{proof}

\subsection{Theorem~\ref{thm:WL}: Weak Leopoldt property}
\begin{proof}[Proof of Theorem~\ref{thm:WL}]
Let $z$ be the nonzero base class of a localized cyclic norm system of positive rank $j$. Use the Smith model \eqref{eq:smithB}, without assuming $q=0$. Suppose to the contrary that $q>0$. Then there is a zero row in $B_0$; fix one such row, say row $h+1$. The kernel $H$ is the direct summand of $P_0=D^{h+q+r}$ spanned by the last $q+r$ coordinate vectors, and the inclusion $\bigwedge_D^jH\hookrightarrow\bigwedge_D^jP_0$ is split. Write $z=\varpi^\alpha z_0$ where $\alpha\geq0$ and $z_0$ is primitive, meaning its reduction in $\bigwedge_k^j(P_0/\varpi P_0)$ is nonzero. This is possible because $H$ is free and the inclusion is split. Choose $n\geq1$ with $en>\alpha$. It is important here to allow arbitrary cyclic depth, since a class in $\bigwedge_D^jH$ may have arbitrarily large content $\varpi^\alpha$.

In the finite-dimensional vector space $P_0/\varpi P_0$, every nonzero positive-degree wedge has a nonzero contraction by some linear functional: express it in the coordinate wedge basis, take a nonzero coefficient, and contract by one of the coordinate functionals in its wedge index set. The coefficient of the remaining index set is then the chosen coefficient up to sign, and cannot cancel with a distinct wedge index set. Hence the condition on a matrix $L'\in\Mat_{h+q,h+q+r}(k)$ that
\begin{equation}\label{eq:openzero}
 \iota_{L'_{h+1,\bullet}}(\overline z_0)\ne0
\end{equation}
defines a nonempty Zariski-open subset invariant under scalar multiplication. Apply Proposition~\ref{prop:generic} with $m=n$ and this open set to choose an admissible prime $\ell$. In $B=B_{\ell,n}$ the row in question has zero augmentation, so write it as $u\eta$ as in Lemma~\ref{lem:zero}. By that lemma, $\overline\eta_0$ is precisely row $h+1$ of $[u]B\bmod\varpi$, and satisfies \eqref{eq:openzero}.

Let $z_{\ell,n}$ be the integral auxiliary class. Its augmentation is $a_{\ell,n}z$ with $a_{\ell,n}\in D^\times$ by \eqref{eq:normrel} and the identification \eqref{eq:corj}. Lemma~\ref{lem:zero} yields
\[
 a_{\ell,n}\varpi^\alpha\iota_{\eta_0}(z_0)\in p^n\bigwedge_D^{j-1}P_0.
\]
Because $a_{\ell,n}$ is a unit, division by $a_{\ell,n}\varpi^\alpha$ in the free $D$-module gives $\iota_{\eta_0}(z_0)\in\varpi^{en-\alpha}\bigwedge_D^{j-1}P_0$. The exponent is positive. Reducing modulo $\varpi$ contradicts \eqref{eq:openzero}. Thus $q=0$.

Since $K=\Frac(\Lambda)$, this is equivalent to $\rank_\Lambda H^2_\Iw=0$. Lemma~\ref{lem:minimal} now gives $\rank_\Lambda H^1_\Iw=r$. Since $z\ne0$ in its $j$-th localized exterior power, $j\leq r$. This proves the theorem, and also shows that if $r=0$ there is no nonzero cyclic norm system of positive rank under the irreducibility assumption.
\end{proof}

\subsection{Optimal determinant corestriction: Theorem~\ref{thm:corestr}}
\begin{proof}[Proof of Theorem~\ref{thm:corestr}]
Under the weak Leopoldt property, $q=0$ in \eqref{eq:smithY}. Thus $H$ is free of rank $r$, $b=\sum_{i=1}^h a_i$, and $\Fitt_D^0(Y)=(\varpi^b)$ by the Smith presentation. If $h=0$ then both minimal complexes are concentrated in degree one, with ranks $r$ over $D$ and $R$, respectively. Their degree-$r$ exterior power augmentation is surjective, so the theorem follows (Dirichlet's theorem supplies the primes). Suppose $h>0$.

For each admissible pair the model in Lemma~\ref{lem:minimal} has the exact augmentation required in Proposition~\ref{prop:algebra}. The image $\mathcal N_{\ell,n}^{(r)}$ is the augmentation image of the exterior bidual of its kernel, by the construction of \eqref{eq:corj}. The lower bound \eqref{eq:lower} gives (i). For each $m\geq1$, apply Proposition~\ref{prop:generic} to the nonempty scalar-invariant open set in Proposition~\ref{prop:algebra}. The same primes give the upper bound \eqref{eq:upper} at all depths up to $m$. This proves (ii). The lower bound always contains $\varpi^b\bigwedge_D^rH$, and taking $m=n\geq\max(1,b)$ gives a prime realizing equality with this lattice. Intersecting proves (iii). If $e\leq p-1$, equation~\eqref{eq:depth} gives $d_e(n)=en$, so the bounds at the primes in (ii) coincide for every $n$. Every norm image is a sublattice of the free rank-one module $\bigwedge_D^rH$; (i) bounds the index and (ii) realizes the bound simultaneously. This proves (iv).
\end{proof}

\subsection{Euler system divisibility: Theorem~\ref{thm:main}}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:WL} gives weak Leopoldt property, and the rank assertion from the nonzero cyclic norm system. Choose $n\geq\max(1,\length_D Y)$ and a prime furnished by Theorem~\ref{thm:corestr}(ii). Then
\[
 a_{\ell,n}z=\cor_{\ell,n}^{(r)}z_{\ell,n}\in\mathcal N_{\ell,n}^{(r)}=\Fitt_D^0(Y)\bigwedge_D^rH.
\]
Dividing by the unit $a_{\ell,n}$ gives the claimed lattice inclusion. Since the ambient lattice is free of rank one and $z\ne0$, its quotient by $Dz$ has length at least $\length_D Y$. This proves \eqref{eq:mainlength}.

If the system arises from an integral Iwasawa-level Euler system, exterior biduals commute with localization, and the quotient in \eqref{eq:mainchar} is a finitely generated torsion $\Lambda$-module. Indeed $H^1_\Iw$ has rank $r$, its $r$-th bidual has rank one, and the base class is nonzero at the generic point. For any finitely generated torsion $\Lambda$-module $N$, the localization of its characteristic ideal at the coefficient prime is $(\varpi^{\length_DN_{(\varpi)}})$, by the definition $\Char_\Lambda(N)=\prod_{\operatorname{ht}\mathfrak p=1}\mathfrak p^{\length_{\Lambda_{\mathfrak p}}N_{\mathfrak p}}$. Only finitely many factors are nontrivial, since a nonzero common annihilator has finitely many height-one prime divisors in $\OO[[t]]$. Thus \eqref{eq:mainlength} is exactly \eqref{eq:mainchar}, with the indicated direction of inclusion.

For the determinant assertion, use the cohomological determinant convention
\[
 \det C=\bigotimes_i(\det C^i)^{(-1)^i},\qquad \Delta_D(T)=\det_D^{-1}C.
\]
Over $K$, $H^2(C_K)=0$, so the canonical cohomological trivialization identifies $\Delta_D(T)_K$ with $\bigwedge_K^rH_K$. In the Smith model with $q=0$, the complex is the direct sum of the $r$ free generators in degree one and the elementary complexes $[D\xrightarrow{\varpi^{a_i}}D]$ in degrees one and two. For one such complex, if $e_i,f_i$ are its chosen source and target bases, the generator $e_i\otimes f_i^{-1}$ of its inverse determinant is sent, by the acyclic determinant trivialization, to $\varpi^{a_i}$: this follows from $d(e_i)=\varpi^{a_i}f_i$. Multiplying these factors, and allowing only the harmless determinant sign from ordering the direct summands, gives the equality of lattices
\begin{equation}\label{eq:detlattice}
 \vartheta(\Delta_D(T))=\varpi^b\bigwedge_D^rH=\Fitt_D^0(Y)\bigwedge_D^rH.
\end{equation}
The proved inclusion of $z$ in this lattice is precisely $\vartheta^{-1}(z)\in\Delta_D(T)$, and defines the integral zeta morphism sending $1$ to $\vartheta^{-1}(z)$. This completes the proof.
\end{proof}

\begin{corollary}[Reconstruction of the determinant lattice]\label{cor:det}
Under the hypotheses of Theorem~\ref{thm:corestr}, the inverse determinant lattice, viewed in $\bigwedge_K^rH_K$ by $\vartheta$, is the intersection of the images of all integral determinant corestrictions:
\[
 \vartheta(\Delta_D(T))=\bigcap_{\ell,n}\mathcal N_{\ell,n}^{(r)}.
\]
\end{corollary}
\begin{proof}
Combine Theorem~\ref{thm:corestr}(iii) and \eqref{eq:detlattice}.
\end{proof}

\section{Cyclotomic Iwasawa main conjecture}\label{sec:allprimes}

Fix a nonzero integral Iwasawa-level class $\mathbf c=\mathbf c_\Q$ of degree $r$ as in Theorem~\ref{thm:main}, including its auxiliary norm relations. The support $S$, the lattice $T$, and the branch of the cyclotomic tower are fixed throughout. Write
\[
  \mathcal H=\bid{\Lambda}{r}H^1_\Iw,\qquad
  Q_{\mathbf c}=\mathcal H/\Lambda\mathbf c,\qquad Y_\Lambda=H^2_\Iw .
\]
Both $Q_{\mathbf c}$ and $Y_\Lambda$ are finitely generated torsion modules by Theorems~\ref{thm:WL} and~\ref{thm:main}. When $T$ comes with a distinguished zeta class, normalized for the same support and lattice, the cohomological formulation of the \emph{cyclotomic Iwasawa main conjecture} predicts
\begin{equation}\label{eq:globalcoh}
  \Char_\Lambda(Q_{\mathbf c})=\Char_\Lambda(Y_\Lambda).
\end{equation}
We remark that this formulation specifies the normalization of $\mathbf c$ as part of the arithmetic data. Multiplying $\mathbf c$ by a nonzero $a\in\Lambda$ preserves integral Euler system relations if one multiplies all classes by $a$. The exact sequence with successive terms $\Lambda\mathbf c/\Lambda a\mathbf c$, $Q_{a\mathbf c}$ and $Q_{\mathbf c}$ shows that the left side of \eqref{eq:globalcoh} acquires the factor $(a)$. In particular $a=t$ changes the conjectural equality at $(t)$ while acting invertibly at $(\varpi)$.

\subsection{Cyclotomic Iwasawa main conjecture with Euler systems}
Put $\Lambda_L=\Lambda[1/p]=\Lambda[1/\varpi]$. Its elements are power series with coefficients in $L$ having bounded denominators. By Weierstrass preparation theorem, each height-one prime of $\Lambda=\OO[[t]]$ other than $(\varpi)$ is generated by a unique monic irreducible distinguished polynomial $P(t)$ of positive degree.

For a height-one prime $\mathfrak q$ write $D_{\mathfrak q}=\Lambda_{\mathfrak q}$ and $v_{\mathfrak q}$ for its valuation with value one on a uniformizer. For a finite torsion $\Lambda$-module $N$ put $m_{\mathfrak q}(N)=\length_{D_{\mathfrak q}}N_{\mathfrak q}$ and $\mu(N)=m_{(\varpi)}(N)$. Unique factorization gives
\[
 \Char_\Lambda(N)=
 (\varpi^{\mu(N)})\prod_P (P(t))^{m_{(P)}(N)}.
\]
Only finitely many factors differ from the unit ideal. In particular, equality after inverting $p$ determines the multiplicity of each individual $P$, including repeated factors.

\begin{theorem}[Cyclotomic Iwasawa main conjecture]\label{thm:glue}
Under the hypotheses above, suppose that an Euler system bound for the specified class gives
\begin{equation}\label{eq:rationalinput}
 \Char_\Lambda(Q_{\mathbf c})\Lambda_L\ \subseteq\
 \Char_\Lambda(Y_\Lambda)\Lambda_L .
\end{equation}
Then $\Char_\Lambda(Q_{\mathbf c})\subseteq\Char_\Lambda(Y_\Lambda)$ in $\Lambda$. If \eqref{eq:rationalinput} is an equality, then
\begin{equation}\label{eq:globaldefect}
 \Char_\Lambda(Q_{\mathbf c})=(\varpi^\delta)\Char_\Lambda(Y_\Lambda),
 \qquad
 \delta=\length_D(\textstyle\bigwedge_D^r H/Dz)-\length_DY\geq0 .
\end{equation}
In this case \eqref{eq:globalcoh} holds precisely when $z$ generates the inverse determinant lattice $\vartheta(\Delta_D(T))$ over $D$.
\end{theorem}
\begin{proof}
At any $(P)$ outside the support of $Y_\Lambda$, the required inequality holds already by integrality of $\mathbf c$, since $m_{(P)}(Y_\Lambda)=0$. There are only finitely many remaining $(P)$. At each of them, localization of \eqref{eq:rationalinput} gives $m_{(P)}(Q_{\mathbf c})\geq m_{(P)}(Y_\Lambda)$ because the two ideals in the DVR are powers of its maximal ideal. At $(\varpi)$ the identical inequality is \eqref{eq:mainlength}, since exterior biduals commute with localization and $H$ is free. Multiplying the prime powers proves the integral inclusion. Under rational equality their exponents agree for every $P$, leaving exactly the factor in \eqref{eq:globaldefect}. Finally \eqref{eq:detlattice} identifies $\vartheta(\Delta_D(T))$ with $\varpi^{\length_D Y}\bigwedge_D^rH$. Its quotient by $Dz$ has length $\delta$, which proves the last assertion.
\end{proof}

The normalized determinant formulation can also be made over $\Lambda$. Let $C_\Lambda=\RG_\Iw(\Q,S,T)$ and $\Delta_\Lambda=\det_\Lambda^{-1} C_\Lambda$. The derived fibre at the maximal ideal $(\varpi,t)$ computes the cohomology of $\overline T$. Its degree-zero invariants vanish: absolute irreducibility would otherwise force $\overline T$ to be trivial, contrary to $r\geq1$. Its cohomology above degree two vanishes by cohomological dimension. Minimal cancellation as in Lemma~\ref{lem:minimal} therefore gives a two-term finite free model over $\Lambda$ in degrees one and two. Localizing this model at any height-one prime gives a free first cohomology and a finite-length second cohomology. The Smith-form proof of \eqref{eq:detlattice} at that DVR gives
\[
 \vartheta((\Delta_\Lambda)_{\mathfrak q})
 =\mathfrak q^{m_{\mathfrak q}(Y_\Lambda)}\mathcal H_{\mathfrak q}
 \quad\text{inside }\mathcal H\otimes_\Lambda K .
\]
Here $\vartheta$ is the generic determinant identification. Consequently \eqref{eq:globalcoh} says precisely that $\vartheta^{-1}(\mathbf c)$ generates $\Delta_\Lambda$. Indeed, after choosing a basis of this invertible module over the local ring $\Lambda$, the coordinate of the rational element is in $K^\times$. It is a unit of $\Lambda$ precisely when all its height-one valuations vanish. The same argument with nonnegative valuations characterizes membership in $\Delta_\Lambda$ and proves the determinant interpretation of the one-sided inclusion.

\begin{remark}
    We remark that the inclusion \eqref{eq:rationalinput} is less technical than the Euler system argument at $(\varpi)$ developed in this article. It is valid under the assumption $\mathrm{Hyp}(\Q_{\infty}, V)$ on \cite[page 41]{Ru} for rank-one Euler systems, see \cite[Theorem 2.3.4]{Ru}.
\end{remark}

\subsection{Cyclotomic Iwasawa main conjecture for $p$-ordinary Galois representations}
We give a formulation in which the Selmer comparison follows from the local conditions. Let
\[
 0\longrightarrow T^+\longrightarrow T\longrightarrow T^-\longrightarrow0
\]
be an exact sequence of $G_{\Q_p}$-lattices with $T^-$ free of rank $r$. Write $A^*=T^\dagger\otimes_\OO(L/\OO)$ for the discrete Tate dual. In this subsection $(-)^\vee$ denotes Pontryagin duality with target $\Q_p/\Z_p$, with contragredient Galois action. To identify $A^*$ with the Pontryagin Tate dual of $T$, choose an additive character $L/\OO\to\Q_p/\Z_p$ whose kernel contains no nonzero $\OO$-submodule. For example take $x\mapsto\operatorname{Tr}_{L/\Q_p}(\xi x)\bmod\Z_p$ with $\xi$ a generator of the inverse different. The perfect trace pairing of $\OO$ with its inverse different gives the claimed identification. Changing $\xi$ multiplies the pairing by an $\OO$-unit and preserves orthogonal complements of $\OO$-submodules.

For $F=\Q_j$ and a finite $w$ over $S$, write $L_{j,w}\subset H^1(F_w,T)$ for the compact local condition. At $p$ take the image of $H^1(F_w,T^+)$, using the fixed embedding at $p$. At other finite places in $S$ one may take any closed $\OO$-submodules invariant as a family under $\Gal(F/\Q)$ and compatible with corestriction (summing over the places above $w$). Let $L_{j,w}^{\perp}\subset H^1(F_w,A^*)$ be its annihilator under local Tate duality. Define
\[
 \operatorname{Sel}_j=
 \ker\!\left(H^1(G_{F,S},A^*)\longrightarrow
       \bigoplus_{w\mid S_f} H^1(F_w,A^*)/L_{j,w}^{\perp}\right),
 \qquad X=\left(\varinjlim_j\operatorname{Sel}_j\right)^\vee ,
\]
where $S_f$ is the set of finite places in $S$. Restriction gives the direct-limit maps by adjointness with corestriction. The global group in this definition imposes unramifiedness outside $S$. Set
\[
 W_p=H^1\!\left(\Q_p,T^-\otimes_\OO\Lambda(\Psi^{-1})\right)
                    \otimes_\Lambda D .
\]

\begin{proposition}\label{prop:selmer}
The module $W_p$ is free of rank $r$, and localization at $p$ followed by projection to $T^-$ occurs in an exact sequence
\begin{equation}\label{eq:selmer}
 H\xrightarrow{\mathrm{loc}}W_p\longrightarrow X\otimes_\Lambda D
                  \longrightarrow Y\longrightarrow0 .
\end{equation}
\end{proposition}
\begin{proof}
At the finite layer $F=\Q_j$, Poitou--Tate duality for $T$ and its discrete dual gives an exact sequence
\[
 \begin{aligned}
 H^1(G_{F,S},T)&\longrightarrow
 \bigoplus_{w\mid S_f} H^1(F_w,T)/L_{j,w}
 \longrightarrow\operatorname{Sel}_j^\vee \longrightarrow H^2(G_{F,S},T)
 \longrightarrow\bigoplus_{w\mid S_f}H^2(F_w,T).
 \end{aligned}
\]
Indeed, in the ordinary Poitou--Tate sequence the term after local $H^1$ is $H^1(G_{F,S},A^*)^\vee$. The annihilator of the image of $\bigoplus_w L_{j,w}$ in this term is exactly $\operatorname{Sel}_j$, by the local description of the Poitou--Tate map. The image is compact, hence closed. Quotienting the two successive terms by these local conditions and their image gives the displayed exact sequence. The Tate terms at the real places vanish. These constructions commute with corestriction on compact groups and its transpose on the discrete groups.

Inverse limits preserve this exactness. All terms and the intervening images are compact Hausdorff, and the difference-map argument in Section~\ref{sec:coh} applies to their towers. In particular the inverse limit of the local quotients is the quotient of the inverse limit of the local groups by the inverse limit of $L_{j,w}$, taking direct sums over places at each layer. Local Shapiro identifies the inverse limit of the groups over places above a rational $v$ with the cohomology of $T\otimes_\OO\Lambda(\Psi^{-1})$ at $v$; at finite layers the permutation module decomposes according to the places over $v$. The inverse limit of the Selmer duals is $X$. Tensoring with the flat ring $D$ preserves exactness.

At $v\ne p$ the localized local complexes are acyclic by Lemma~\ref{lem:local}, so their local quotients in degree one vanish as well. At $p$ the argument of that lemma applies separately to $T,T^+,T^-$: the residual images before cyclotomic twisting are finite and inertia has infinite image in $\Gamma$. For each of these lattices the localized minimal local complex is concentrated in degree one, with rank equal to the $\OO$-rank of the lattice by the local Euler characteristic. In particular all local terms of degree two on the right vanish. Exactness for the inverse systems of compact groups identifies the inverse limit of the local conditions at $p$ with the image of the corresponding inverse limit for $T^+$. The long exact sequence for the filtration then identifies the localized quotient with $W_p$, since the degree-two group for $T^+$ vanishes there. This proves \eqref{eq:selmer} and the rank assertion.
\end{proof}

\begin{corollary}\label{cor:ordinary}
Assume the hypotheses of Theorem~\ref{thm:main}. Suppose there are a $D$-linear isomorphism $\mathcal R:\bigwedge_D^rW_p\xrightarrow{\sim}D$, a nonzero element $\mathcal L\in K$, and a unit $u_0\in D^\times$ such that
\[
 \mathcal R\bigl((\textstyle\bigwedge_D^r\mathrm{loc})(z)\bigr)=u_0\mathcal L .
\]
Then $X_{(\varpi)}=X\otimes_\Lambda D$ has finite length and
\[
 v_\varpi(\mathcal L)\ \geq\ \length_D X_{(\varpi)}.
\]
\end{corollary}
\begin{proof}
Both $H$ and $W_p$ are free of rank $r$. The nonzero value in the displayed reciprocity identity implies that $\mathrm{loc}$ is an isomorphism over $K$. Its kernel over $D$ is torsion-free and has rank zero, hence is zero. Its cokernel has finite length. As $Y$ has finite length by Theorem~\ref{thm:main}, so does the middle extension $X_{(\varpi)}$ in \eqref{eq:selmer}. Choose generators $h$ and $w$ of the two determinant lattices. Write $z=\alpha h$ and $(\bigwedge^r\mathrm{loc})(h)=\beta w$. By Smith normal form $v_\varpi(\beta)=\length_D(W_p/\mathrm{loc}(H))$. The regulator takes $w$ to a unit. Thus
\[
 \begin{aligned}
 v_\varpi(\mathcal L)-\length_D X_{(\varpi)}
 &=v_\varpi(\alpha)+v_\varpi(\beta)
     -\length_D(W_p/\mathrm{loc}(H))-\length_DY\\
 &=\length_D(\textstyle\bigwedge_D^r H/Dz)-\length_D Y\ \geq 0
 \end{aligned}
\]
by \eqref{eq:mainlength}.
\end{proof}

\subsection{Iwasawa main conjecture for $p$-ordinary modular forms}
By the Euler system argument at $(\varpi)$, we can improve the main theorem in \cite{Xu}, i.e. \cite[Theorem A]{Xu}. For more concrete definitions, notations and conventions, we invite readers to the article \cite{Xu}.

Let $f \in S_{k}(\Gamma_{0}(N))$ be a normalized newform of even weight $k = 2r \geq 2$, level $N$, and trivial nebentype. Let $p \geq 5$ be a prime with $p \nmid N$, and suppose that $f$ is $p$-ordinary, meaning that its $p$-th Fourier coefficient is a $p$-adic unit (under the fixed embedding $\iota_{p}: \barQQ \hookrightarrow \barQQ_p$).

Let $\QQ_{\infty}/\QQ$ be the cyclotomic $\ZZ_p$-extension of $\QQ$, and put $\Gamma := \Gal(\QQ_{\infty}/\QQ)$ with cyclotomic Iwasawa algebra $\Lambda := \calO[[{\Gamma}]]$, where $\calO$ is the ring of integers of a sufficiently large finite extension $L/\QQ_p$ (containing all Fourier coefficients of $f$ under $\iota_p$) with uniformizer $\varpi$.

On the algebraic side, we consider the classical ordinary Selmer group $\Sel_{\ord}(T/\QQ_{\infty})$ defined using the $p$-ordinary filtration arising from the $p$-ordinarity of $f$ on $T := T_{f}(k-1)$, where $T_{f}$ is the canonical lattice in \cite[Section 8.3]{Ka} of the Galois representation $V_{f}$ attached to $f$ by Deligne. Let $X_{\ord}(f/\QQ_{\infty})$ be the Pontryagin dual of $\Sel_{\ord}(f/\QQ_{\infty})$; it is a finitely generated $\Lambda$-module.

On the analytic side, let $\calL_p(f/\QQ) \in \Lambda[1/p]$ be the $p$-adic $L$-function attached to $f$. We use the normalization defined through the explicit reciprocity law for the Beilinson--Kato zeta element in \cite[Theorem 16.6]{Ka}.

\begin{theorem}[Kato's Iwasawa main conjecture] \label{main:A}
Let $f \in S_{k}(\Gamma_{0}(N))$ be a normalized newform of even weight $k \geq 2$ with trivial nebentype. Suppose that $p \geq 5$, that $p \nmid N$, and that $f$ is $p$-ordinary. If, moreover, the residual Galois representation $\barV_{f}$ is absolutely irreducible, then:
\begin{enumerate}[label = \rm (\arabic*)]
    \item The Selmer group $X_{\ord}(f/\QQ_{\infty})$ is $\Lambda$-torsion.
    \item The equality $(\calL_{p}(f/\QQ)) = \chari_\Lambda X_\ordi(f/\QQ_{\infty})$ holds as ideals in $\Lambda$.
\end{enumerate}
\end{theorem}
\begin{proof}
    The proof follows from the same way as \cite[Theorem 5.7]{Xu}, replacing the application of \cite[Theorem 5.6(3)]{Xu} by the Euler system argument at prime $(\varpi)$ in this article.
\end{proof}

\end{document}